\documentclass[10pt,reqno]{amsart}
\usepackage[letterpaper,margin=1.1in,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{
  pdftitle={Third-order uniformity and primes in a fixed residue class},
  pdfauthor={William Zhou},
  pdfsubject={Analytic number theory},
  pdfkeywords={Bombieri-Vinogradov theorem, primes in arithmetic progressions, Gowers norms}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\T}{\mathbb R/\mathbb Z}
\newcommand{\C}{\mathcal C}
\newcommand{\ind}{\mathbf 1}
\newcommand{\pr}{\mathbb P}
\newcommand{\wh}{\widehat}
\newcommand{\ov}{\overline}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\lgx}{\log_2}
\newcommand{\dd}{\mathrm d}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\arxref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Third-order uniformity and primes in a fixed residue class]%
{Third-order uniformity and primes in a fixed residue class}
\author{William Zhou}
\subjclass[2020]{Primary 11N13, 11N36. Secondary 11B30, 11L07}
\keywords{Bombieri--Vinogradov theorem, primes in arithmetic progressions,
Gowers norms, bilinear forms}
\begin{document}
\begin{abstract}
For a fixed nonzero integer $a$ we give an argument for the estimate
\[
  \sum_{\substack{q\le x^{1/2+10^{-8}}\\(q,a)=1}}
  \max_{2\le y\le x}
  \left|\pi(y;q,a)-\frac{\pi(y)}{\varphi(q)}\right|
  \ll_{a,A} x(\log x)^{-A}
\]
for each $A>0$. We use the amplification of Pouly in the form
corrected by Li. A Fourier expansion in the complementary column
of a matrix of prescribed determinant separates the terms requiring
additive uniformity from those admitting cancellation at an auxiliary
prime. Only four linear forms remain in the zero mode. We estimate
the resulting third-order Gowers average of a convolution by counting
equal frequencies in a bipartite graph.
\end{abstract}
\maketitle
\tableofcontents
\clearpage

\section{Introduction}
Let $\pi(y;q,a)$ count primes $p\le y$ with $p\equiv a\pmod q$,
and put $\psi(y;q,a)=\sum_{n\le y,\ n\equiv a\bmod q}\Lambda(n)$.
The Bombieri--Vinogradov theorem \cite{Bom,Vin} allows the
residue class to vary with the modulus and gives an arbitrary
logarithmic saving up to $x^{1/2}(\log x)^{-B}$, where $B$ depends
on the saving. We consider a single integer $a$ throughout the
sum over moduli. In this setting one can exploit the equation
$mn-a=qr$ with the same constant term in different congruences.

\begin{thm}\label{main}
Fix $a\in\Z\setminus\{0\}$ and $A>0$. For $x\ge3$ and
$0<\eta<1/96{,}000{,}000$ one has
\begin{equation}\label{primebound}
 \sum_{\substack{q\le x^{1/2+\eta}\\(q,a)=1}}
 \max_{2\le y\le x}
 \abs{\pi(y;q,a)-\frac{\pi(y)}{\varphi(q)}}
 \ll_{a,A,\eta}\frac{x}{(\log x)^A}.
\end{equation}
The same bound holds with $\psi(y;q,a)-y/\varphi(q)$ in the
absolute value. In particular one may take $\eta=10^{-8}$.
\end{thm}

No condition on the factorization of $q$ is imposed.
The maximum in \eqref{primebound} is over the endpoint alone.
The implied constant is ineffective, owing to Siegel--Walfisz.
We use the classical formulations in
\cite[Corollary 5.29 and Theorem 17.1]{IK}.

\subsection{Previous work}
Bombieri, Friedlander and Iwaniec \cite{BFI,BFI2,BFI3,BFIc}
developed the theory of primes in a fixed residue class beyond
the square root. For the dependence of the error on the length
of the modulus interval, see \cite[Theorem A]{M}. Two ways of
obtaining arbitrary logarithmic savings in this range are to
restrict the prime factors of the moduli, as in Zhang \cite{Zhang}
and Polymath \cite{Poly}, or to prescribe a divisor of a suitable
size, as in Maynard \cite{M}.

For unrestricted moduli, Pouly \cite[Theorem 1.1]{B} gave
\eqref{primebound} for some absolute $\eta>0$. His argument uses
a bilinear estimate of Pei \cite[Theorem 1.2]{P} for Gowers
averages. Li \cite{L} obtained $\eta=2^{-2^{319}}$ by making the
losses explicit. He also observed that fixing a direction in the
amplification leaves a free coefficient \cite[Lemma 4.3]{L}.
We retain this coefficient throughout the count. See also
\cite[Section 2]{B} for Pouly's revised argument.
In a subsequent paper Pouly \cite[Theorem 1.2]{Shifts} obtained
$\eta=2^{-2^{52}}$ by a three-shift argument for Pei's bilinear
estimate. Here we use a different estimate specific to the third
Gowers norm.

\subsection{The central product}
Consider a term in a decomposition of the prime indicator in
which four variables have size close to $x^{1/4}$. Pair them to
form $m$ and $n$. When $q$ is slightly larger than $\sqrt x$,
summing in $m$ by counting an interval in one residue class may
incur an error of the same size as the sum. The useful feature
is that the coefficient of $m$ is itself a convolution. More
generally, on the longer side of each central product we have
$m=uv$ with both factors of size at least $M^{3/10}$, where $M$
is the scale of $m$.

The proof separates two questions. First, how much additive
uniformity of a weight on $m$ suffices for cancellation in
$mn\equiv a\pmod q$? Second, after subtraction of a model built
from Ramanujan sums, does a convolution have this uniformity?
The connection between the questions is quantitative. If the
remainder has $U^3$ norm at most $Y^{-c}$, $Y=\sqrt{x}$, the
amplification below permits the larger product scale to exceed
$Y$ by a factor $Y^{c/(32\cdot24)}$. Passing from $Y$ to $x$
gives the restriction $\eta<c/(32\cdot24\cdot2)$.

\subsection{Outline of the proof}
Three applications of Cauchy--Schwarz in the amplification
of Pouly and Li leave four functions of one column $v$ of an
integral matrix $(v,w)$ with prescribed determinant. The argument
in \cite[Section 3]{B} and \cite[Section 5]{L} passes to eight
linear forms and uses the seventh Gowers norm. Instead, for
primitive $v$, we expand in the periodic coordinate of $w$
parallel to $v$. At a nonzero frequency, pairing two rational
changes of basis gives the phase $e_P(C/(xy))$ in independent
coordinates modulo an auxiliary prime $P$. Its average after
four differences in each coordinate is $O(P^{-1})$. At frequency
zero the four original forms remain, and we can use the product
of two $U^3$ norms. This proves Proposition~\ref{columnprop}
in Sections~\ref{column}--\ref{boundary}.

Sections~\ref{graph} and~\ref{mixed} treat a mixed cube with a
convolution at one vertex. A large average selects a frequency
for each of many shifts. The Fourier bound limits the mass of
each frequency, whereas a common neighbour argument forces many
equal frequencies. The long and short spacings in Lemma~\ref{dense}
are used together to recover the labels at the resolution of
the frequency lattice. The resulting Proposition~\ref{direct}
is applied in Section~\ref{model} to the convolution model of
\cite{B,L}. We give the estimates for the larger range of
parameters needed here.

Section~\ref{rawsection} establishes the congruence estimate for
the uniform remainder. Section~\ref{central} treats the model using
the trilinear estimate of Bettin and Chandee \cite{BC}.
Section~\ref{primes} completes the reduction to primes using
Fouvry and Radziwi\l\l\ \cite{FR} and Maynard \cite{M}.
Appendix~\ref{short} isolates the gain from the determinant
estimate using Pei's original bound. Appendix~\ref{entropy}
gives a projection inequality for Pei's cube construction which
can be used independently of the third-order argument.

\subsection{Notation}
Write $e(t)=\exp(2\pi i t)$, $e_p(t)=e(t/p)$ and $\|\cdot\|_{\T}$
for distance to the nearest integer. We take normalized averages and
Fourier transforms on finite groups, in particular
$\wh f(\xi)=\E_x f(x)e_p(-x\xi)$ on $\F_p$.
Write $\C z=\ov z$, $\Delta_h f(x)=f(x+h)\ov{f(x)}$ and
\[
 \|f\|_{U^r}^{2^r}=\E_{x,h_1,\ldots,h_r}
             \Delta_{h_1}\cdots\Delta_{h_r}f(x).
\]
A one-bounded function has modulus at most one. The notation
$m\sim M$ means $M<m\le2M$. A normalized sum on an integer
interval may use its length in the denominator, changing the bounds
only by absolute factors. The notation $X^{o(1)}$ in upper bounds
allows $O_\epsilon(X^\epsilon)$ for every fixed $\epsilon>0$.
All displayed terminating decimals are exact.

For the Gowers norms \cite{Gow} we use the standard identities
\[
 \|f\|_{U^2}^4=\sum_\xi|\wh f(\xi)|^4,\qquad
 \|f\|_{U^3}^8=\E_h\|\Delta_h f\|_{U^2}^4.
\]
The same cube formula with Lebesgue integration defines $U^3$ on
bounded compactly supported functions on $\R$. We use the
Gowers--Cauchy--Schwarz inequality, which bounds a mixed cube
average by the product of the corresponding Gowers norms.

\section{Four forms on one column}\label{column}
The height of a rational number is the larger of the absolute
numerator and positive denominator in lowest terms. Real vector norms
are Euclidean unless marked otherwise. Matrix norms are the associated
operator norms. Functions defined on the
integers have value zero at a noninteger argument.

\begin{prop}[A determinant estimate]\label{columnprop}
Fix $c>0$. Let $2\le H_1\le Y^{8\cdot10^{-6}}$, $1\le |D|\le H_1$,
$1\le m\le H_1$ with $D,m$ integers, and let $p_0$ be prime.
Suppose $V_1,W_1,p_0$ all lie in $[Y/H_1,YH_1]$. Let $W(v,w)$
be a one-bounded function of $(v,w)\bmod m$ times the indicator
of an intersection of at most $J$ half-spaces in $\R^4$,
open or closed, with integral normals of sup norm at most $H_1$.
Assume its support satisfies
\[
 V_1\le \|v\|\le 100 V_1,\qquad \|w\|\le W_1.
\]
Let $\lambda_i$, $1\le i\le4$, be pairwise nonproportional
linear forms on $\mathbb Q^2$ with coefficient heights at most $H_1$.
Let $f_i$ be one-bounded functions supported on the integers in
$(-p_0/2,p_0/2)$, identified with functions on $\F_{p_0}$. If
$\|f_1\|_{U^3(\F_{p_0})}\|f_2\|_{U^3(\F_{p_0})}\le Y^{-c}$, then for every $U\ge1$,
\begin{align}
 &\abs{\sum_{\substack{v,w\in\Z^2\\\det(v,w)=D}}
 W(v,w)\prod_{i=1}^4 f_i(\lambda_i(v))}
 \ll_{c,J} Y^{2-2\cdot10^{-5}}\nonumber\\
 &\hspace{12mm}+
 Y^{o(1)}\sum_{d\mid |D|}
 \frac{d W_1}{V_1}
 \left(\frac{(V_1/d)^2}{U}
       +mU (p_0+V_1/d)^2Y^{-c}\right).
 \label{columnbound}
\end{align}
\end{prop}

Write $v=d v_0$ with $v_0$ primitive. Thus $d\mid |D|$.
For each choice use $D/d$, $W(d v_0,w)$ and $d\lambda_i$ in
the sum. Relabel the variables and determinant and put
\[
 R_v=V_1/d,\qquad H=H_1^2 .
\]
Henceforth $v$ is primitive, the normals and coefficient heights
are at most $H$, and on the support $R_v\le\|v\|\le100R_v$,
$\|w\|\le W_1$. We have
\begin{equation}\label{height}
 H\le Y^{16\cdot10^{-6}},\quad
 Y/H\le R_v,W_1\le YH,\qquad m\le H_1.
\end{equation}

Write $\Phi(v)=\prod_i f_i(\lambda_i(v))$. Fix the residue classes
$v\equiv a$, $w\equiv b\bmod m$. Discard incompatible choices, so
$\det(a,b)=D\bmod m$ and the entries of $a$ together with $m$ have
gcd one. For $v$ in this class there is an integral complement $w$
of determinant $D$ in class $b$. Indeed an integral complement
exists by primitivity, and modulo $m$ the nullspace of $\det(a,\cdot)$
is generated freely by $a$, by completion to an invertible matrix.
All the complements in class $b$ therefore differ by multiples of $mv$.
Their common coordinate on a circle of length $m$ is
\begin{equation}\label{theta}
 \theta_b(v)=\frac{\langle w,v\rangle}{\|v\|^2}\pmod m .
\end{equation}
Writing $v^\perp=(-v_2,v_1)$, the complements are precisely
\[
 w=t v+Dv^\perp/\|v\|^2,\qquad t\in\theta_b(v)+m\Z .
\]
The main point is cancellation in the nonzero Fourier modes of this
coordinate. We prove that cancellation first.

\section{The change of basis and a local phase}\label{phase}
Let $P$ be a prime in $[Y^{1/5},2Y^{1/5}]$. In this and the next
section $P$ always denotes this auxiliary prime. In particular
$P\nmid mD$. We use the family from \cite[Section 5.2]{L},
\[
 \mathcal G=\{g\in{\rm SL}_2(\mathbb Q)\setminus{\rm SL}_2(\Z):
 Pg\ \text{integral},\ \max(\|g\|,\|g^{-1}\|)\le30\}.
\]
It is closed under inversion. The rank-one matrix $Pg\bmod P$ has
kernel line $L_g$ and image line $L_{g^{-1}}$, by the adjugate formula.
Write $\Gamma_L=\{v\in\Z^2:v\bmod P\in L\}$ for the lattice of index $P$
associated to a line $L$ in $\F_P^2$.

\begin{lem}[Counting with the line fixed]\label{line}
For each $L$ the number $d(L)=\#\{g\in\mathcal G:L_g=L\}$ satisfies
$P/2\le d(L)\ll P$. For $v\bmod P$ nonzero on $L$, all but $O(1)$
of these matrices satisfy $gv\not\equiv0\bmod P$. For fixed
$\Lambda=g^{-1}\Z^2$ there are $O(1)$ choices of $g$.
\end{lem}
\begin{proof}
This is the line version of \cite[Lemma 5.1]{L}. In its count the
matrices with $L_g=L$ have
$\Gamma_L\subset\Lambda\subset P^{-1}\Gamma_L$ and
$[\Lambda:\Gamma_L]=P$. For the second inclusion use
$P\Lambda\subset\Z^2$ and $g(P\Lambda)=P\Z^2$.
The intermediate lattices correspond to the $P+1$ lines of
$P^{-1}\Gamma_L/\Gamma_L$. For a given lattice two such matrices
differ on the left by an integral matrix of bounded norm.
For fixed nonzero $v\bmod P$ on $L$ the exclusion $gv\equiv0$
forces the single intermediate lattice $\Gamma_L+\Z v/P$.
For the lower bound, consider these $P+1$ lattices independently of
$g$, excluding $\Z^2$. For each of the others, an oriented basis
gives the columns of $g^{-1}$ with $Pg^{-1}$, and hence $Pg$,
integral. Then $g$ is nonintegral, and $\Gamma_L$ is the set of
integral inputs with integral image, by the index. At most $P/5+1$
lattices have a nonzero vector $b/P$ of length below $1/10$.
Indeed $b\in\Gamma_L$ with $0<\|b\|<P/10$ determines the lattice
by adjoining $b/P$ to $\Gamma_L$. One coordinate of $b$ determines
the other modulo $P$ and hence uniquely, by the size bound.
On every remaining lattice take a shortest vector $u$ and complete
it to an oriented basis $(u,w)$, reducing the projection of $w$
on $u$ to length at most $\|u\|/2$. By Minkowski,
$1/10\le\|u\|\le2$. Thus
$\|w\|^2\le\|u\|^{-2}+\|u\|^2/4\le101$. The basis matrix and
its inverse have operator norm below $30$. This gives at least
$P/2$ matrices for large $P$, as required.

\end{proof}

Let $\ell_i$ be primitive integral coefficient rows proportional to
$\lambda_i$. We have $\|\ell_i\|\ll H^2$. A line is good if none of
these four rows vanish on it. At most four lines fail this test.

\subsubsection*{Coordinates on the common input lattice}
For $g$ with $L_g=L$ choose once for $L$ an integral basis $(e,f)$
of determinant one with $e\bmod P$ spanning $L$. We may take
$e=(1,a_0)$, $f=(0,1)$ or $e=(0,1)$, $f=(-1,0)$.
Write an element of $\Gamma_L$ as
$v=t e+P u f$. The vectors $g e$ and $B_g=Pg f$ are integral,
and $B_g\bmod P$ spans $L_{g^{-1}}$. Since $\det(g e,B_g)=P$,
there is an $r_g\in\F_P$ such that
\begin{equation}\label{coord}
 g e\equiv r_g B_g,\quad gv\equiv X_g B_g\pmod P,
 \qquad X_g=u+r_g t\in\F_P .
\end{equation}
The linear coordinate $X_g$ lives on $\Gamma_L/P\Gamma_L$.
Its kernel there is $P g^{-1}\Z^2/P\Gamma_L$.
Thus $g,g'$ over $L$ with distinct lattices have $r_g\ne r_{g'}$
and independent coordinates $(X_g,X_{g'})$.

Suppose $v$ is primitive, $tX_g\ne0\bmod P$. Then $gv$ is
integral and primitive, since its content divides $P$ by applying
$Pg^{-1}$ and $gv\not\equiv0\bmod P$. For any complement
$w$ of determinant $D$, write $w=A e+B f$. We have $tB\equiv D$,
so the integer $z_g\in[0,P)$ for which
$gw+(z_g/P)gv$ is integral satisfies
\begin{equation}\label{cocycle}
 z_g=-D/(tX_g)\quad\text{in }\F_P .
\end{equation}
Indeed $Pg w\equiv B B_g$. In particular, for two such changes
\begin{equation}\label{phaseidentity}
 z_g-z_{g'}=\frac{D(r_g-r_{g'})}{X_g X_{g'}}\quad\text{in }\F_P.
\end{equation}
This identity supplies the cancellation that is lost if one freezes
all the small residue classes before taking the second moment.

\subsubsection*{Residues of the complement}
Fix an input class $v\equiv a_0'\bmod m$ and a compatible complement
class $b_0'$ with $\det(a_0',b_0')=D\bmod m$. For $g$ such that
$g a_0'=a\bmod m$, let $j_g\pmod m$ be determined by
\[
 g b_0'+(j_g/P)a=b\pmod m .
\]
Here reduction of $g$ and division by $P$ modulo $m$ are defined since
$P\nmid m$. There is a unique such $j_g$, since $a$ is unimodular
modulo $m$. Take $n_g\bmod mP$ with
$n_g\equiv z_g\bmod P$, $n_g\equiv j_g\bmod m$.
If $w$ is in class $b_0'$, then $gw+(n_g/P)gv$ is a complement
in class $b$. The component of $w$ perpendicular to $v$ has length
$|D|/\|v\|$. For $\|v\|\gg Y/H$ the bounded norms of $g,g^{-1}$
therefore give
\[
 \theta_b(gv)=\theta_{b_0'}(v)+n_g/P+O(H^3/Y^2)\pmod m .
\]
Consequently, for integer $h$,
\begin{equation}\label{chinese}
 e(h\theta_b(gv)/m)=e(h\theta_{b_0'}(v)/m)
  e_m(h\ov P j_g)\, e_P(h\ov m z_g)+O(|h|H^3/Y^2),
\end{equation}
where $e_q(t)=e(t/q)$, bars in modular products denote inverses, and
the factor at $m=1$ is one. The first factor is common to the matrices
and the second is constant on the fixed input class.

\section{Cancellation at the nonzero modes}\label{osc}
\begin{lem}[Local calculation]\label{local}
For $C\in\F_P^\times$ set $K_C(x,y)=e_P(C/(xy))$ for $xy\ne0$,
and zero otherwise. Then
\[
 \left|\E_{x,y,\mathbf u,\mathbf v}
 \prod_{I,J\subseteq\{1,2,3,4\}}
 \C^{|I|+|J|} K_C\bigg(x+\sum_{i\in I}u_i,
                        y+\sum_{j\in J}v_j\bigg)\right|\ll P^{-1},
\]
where $x,y\in\F_P$ and $\mathbf u,\mathbf v\in\F_P^4$.
\end{lem}
\begin{proof}
Take the base $(x,y)$ and the eight scalar steps independently
uniform on $\F_P$. Only $xy\ne0$ contributes.
Divide the first four steps by $x$, obtaining $\mathbf a$, and the
second four by $y$, obtaining $\mathbf b$. For fixed $\mathbf a,\mathbf b$
with no zero denominators, the alternating product is
\[
 e_P\left(\frac{C}{xy} B(\mathbf a) B(\mathbf b)\right),
 \qquad B(\mathbf a)=\sum_{S\subseteq[4]}
             \frac{(-1)^{|S|}}{1+\sum_{i\in S}a_i}.
\]
The numerator after clearing all denominators is a nonzero polynomial
of degree at most 15. For example at $\mathbf a=(1,1,1,1)$ the sum
is $1/5$ for $P>5$. The proportion giving a zero is $O(1/P)$ by the
polynomial root bound. For the other choices the mean over nonzero
$x,y$ is $-1/(P-1)$, proving the estimate.
\end{proof}

\begin{lem}[Two changes with common input]\label{twochanges}
Fix $g,g'$ with common $L_g=L_{g'}=L$, distinct lattices and good
output lines. Let $\Omega$ be the intersection of a bounded number of
half-planes, contained in $[-10000YH,10000YH]^2$. For $C\ne0$ in $\F_P$,
\begin{equation}\label{twobound}
 \abs{\sum_{\substack{v\in\Gamma_L\cap\Omega\\v\equiv a'_0\bmod m}}
 K_C(X_g,X_{g'})\Phi(gv)\ov{\Phi(g'v)}}
 \ll \frac{Y^2H^2}{P}P^{-1/256}.
\end{equation}
\end{lem}
\begin{proof}
For a row $\ell_i$ let $q_i$ be its primitive perpendicular vector.
For the $i$-th factor of the $g$-block choose the integral step direction
$d_i=mP g^{-1}q_i$. It belongs to $m\Gamma_L$ and is in the kernel
of $\lambda_i g$. It has $X_g(d_i)=0$ and $X_{g'}(d_i)\ne0$.
Indeed, $q_i\bmod P$ does not lie on $L_{g^{-1}}$ by goodness, so
$g^{-1}q_i$ is not integral. Thus $d_i\notin P\Gamma_L$,
using $(m,P)=1$, and the independence in \eqref{coord} proves the claim.
The four directions for the other block have the opposite property.
All eight directions have norm $O(P H^3)$.

Here are details of the passage to full finite-field averages.
On $\Gamma_L$ use the measure $(P/R^2)\sum_v$, with $R=YH$.
Its mass in any fixed dilate of $[-R,R]^2$ is $O(1)$, by counting
cosets of $P\Z^2$. Use the origin function
\[
 F(v)=\ind_{\Omega}(v)\ind_{v\equiv a'_0\bmod m} K_C(X_g,X_{g'}).
\]
To justify the iteration, write $\mu$ for this measure.
If $A$ is one-bounded and invariant in direction $d$, and $B$
is supported on a fixed dilate of the box, then
\begin{align*}
 \left|\int A(v)B(v)\,\dd\mu(v)\right|^2
 &=\left|\int A(v)\E_{0\le j<P}B(v+jd)\,\dd\mu(v)\right|^2\\
 &\ll \E_{j,j'}\int B(v)\overline{B(v+(j'-j)d)}\,\dd\mu(v).
\end{align*}
Indeed the support of the inner average has bounded mass, since
$P\|d_i\|\ll P^2H^3=o(R)$, and the second line follows by
Cauchy--Schwarz and translation invariance. At step $i$ take $A$
to be the product of all remaining translates and conjugates of
the factor killed by $d_i$. This product is still invariant in
that direction. Apply Cauchy--Schwarz also in the earlier shifts,
which have probability measure. After eight steps the $2^8$-th
power of the normalized sum is bounded by a constant times
\begin{equation}\label{localbox}
 \frac P{R^2}\sum_{v\in\Gamma_L}
 \E_{\mathbf s}\prod_{\omega\in\{0,1\}^8}
 \C^{|\omega|} F\left(v+\sum_i\omega_i s_i d_i\right),
\end{equation}
where $s_i$ are independent differences of two uniforms on $[0,P-1]$.
The congruence indicator is unchanged at every vertex.
Replace all the region indicators by the base indicator.
Any error is within $O(P^2H^3)$ of one of the bounding lines.
Even counting all integer points, the normalized error is
$O(P^3H^3/R)=O(P^{-1})$ by \eqref{height} and the size of $P$.

Inside $\Omega$ the coordinates $(X_g,X_{g'})$ can now be averaged
uniformly with an $O(P^{-1})$ normalized error. In fact tile the
plane by half-open squares of side $mP^2$ aligned with the axes.
Every full square has equal numbers in each class of
$\Gamma_L/P\Gamma_L$ after imposing $v\equiv a_0'\bmod m$.
This follows from $P^2\Z^2\subset P\Gamma_L$ and the Chinese
remainder theorem. The incomplete squares lie in boundary strips
of width $O(mP^2)$, and the same error estimate applies.
The steps $s_i\bmod P$ are independent and uniform. Their images
along the eight directions are full steps in precisely the two
groups of four coordinates in Lemma~\ref{local}. That lemma bounds
\eqref{localbox} by $O(P^{-1})$. Taking the $256$-th root and
undoing the normalization gives \eqref{twobound}.
\end{proof}

\begin{prop}[Nonzero Fourier modes]\label{nonzero}
Let $\mathcal Q\subset[-110YH,110YH]^2$ be an intersection of a bounded number of half-planes on which
$\|v\|\ge Y/(4H)$. Under \eqref{height} and the hypotheses for
primitive columns, whenever $1\le |h|\le Y^{1/100}$ we have
\begin{equation}\label{nonzerobound}
 \abs{\sum_{\substack{v\in\mathcal Q\cap\Z^2\ \mathrm{primitive}\\
                         v\equiv a\bmod m}}
        \Phi(v)e(h\theta_b(v)/m)}
 \ll Y^2 H^5 P^{-1/512}.
\end{equation}
No Gowers uniformity is needed here.
\end{prop}
\begin{proof}
The targets on a bad line modulo $P$ contribute $O(Y^2H^2/P)$ by
elementary lattice counting. For each remaining target $v'$ average
the preimages $v=g^{-1}v'$ over $g$ with $L_{g^{-1}}$ equal to
the target line and $v\not\equiv0\bmod P$. These $v$ are integral
and primitive by the argument after \eqref{coord}. Use weight
$1/d(L_{g^{-1}})$ per matrix. By Lemma~\ref{line} the error per
target is $O(P^{-1})$, as the number of preimages with their matrix
labels is $d(L_{g^{-1}})+O(1)$. This replacement is important because
the resulting weight only depends on $g$.

Split the inputs $v$ according to their class $a'_0\bmod m$ and for
each such class choose a compatible $b'_0$. Apply \eqref{chinese} to
each term, at total error $O(Y^2H^2 |h|H^3/Y^2)$ since
$\|v\|\gg Y/H$. For one input class the sum remaining has the form
\[
 \sum_{\substack{v\ \mathrm{primitive}\\ v\equiv a'_0\bmod m}}
 e(h\theta_{b'_0}(v)/m)\,\Sigma(v),
\quad
 \Sigma(v)=\sum_g c_g\,\ind_{\mathcal Q}(gv)
                 \Phi(gv)e_P(h\ov m z_g).
\]
The constants $c_g$ have modulus $\ll 1/P$, and we use only good
output lines and $g a'_0=a\bmod m$. For each $v$ the inner sum
also requires $v\bmod P$ nonzero on $L_g$ and $X_g\ne0$.
These requirements define the sum and \eqref{cocycle} for
nonprimitive inputs as well. By Cauchy--Schwarz, dropping primitivity
in the nonnegative second moment, the square of the displayed sum
is at most
\[
 O(Y^2H^2)\sum_{v\equiv a'_0\bmod m}|\Sigma(v)|^2 .
\]
All nonzero terms have $\|v\|\le 10000YH$. In this second moment pairs
with equal lattices cost $O(Y^2H^2/P)$ by the per-input counts of
Lemma~\ref{line}. For the others we sum over $O(P^3)$ ordered pairs
since there are $P+1$ input lines and $O(P)$ matrices per line.
By \eqref{phaseidentity} the phase is $K_C$ for
$C=h\ov m D(r_g-r_{g'})\ne0\bmod P$. The excluded line $t=0$
inside $\Gamma_L/P\Gamma_L$ can be put back at cost $O(Y^2H^2/P^2)$
per pair before its weight, as it is simply $v\in P\Z^2$.
The zero values of $X_g X_{g'}$ are already excluded by $K_C$.
Apply Lemma~\ref{twochanges} with $\Omega=g^{-1}\mathcal Q\cap
(g')^{-1}\mathcal Q$. Including the weights, the off-diagonal
contribution is
\[
 \ll P^3 P^{-2}(Y^2H^2/P)P^{-1/256}
   =Y^2H^2P^{-1/256}.
\]
Taking square roots and summing at most $m^2$ input classes gives
\eqref{nonzerobound}, with room for the errors.
\end{proof}

\section{The zero mode and the boundary of the region}\label{boundary}
Let $\mathcal Z$ be the given intersection of half-spaces after
removing the content. Impose the sup-norm bounds $\|v\|_\infty\le100 R_v$,
$\|w\|_\infty\le W_1$, and split into a bounded number of disjoint
pieces with $\|v\|_\infty\ge R_v/2$. For the last cut, take the
first coordinate of absolute value at least $R_v/2$ and fix its
sign. These restrictions do not change any contributing pair.
Work on one such convex piece, again called $\mathcal Z$.
Write $w_0(a,b)$ for the one-bounded weight on residue classes.
\subsubsection*{Periodizing at the actual first column}
For each primitive $v$ define the function on $\R/m\Z$
\[
 S_v(t)=\sum_{j\in\Z}\ind_{\mathcal Z}(v,(t+jm)v).
\]
A contributing lift of $t$ has modulus $O(W_1/R_v)=O(H_1^3)$. With
$\alpha=95\cdot10^{-6}$, $K=\lceil Y^{2\alpha}\rceil$ use the normalized
Fej\'er kernel $\mathcal F_K(u)=K^{-1}|\sum_{j=0}^{K-1} e(ju/m)|^2$.
For each compatible class $b$ replace the count of allowed
complements in that class by $(S_v*\mathcal F_K)(\theta_b(v))$.

We give an absolute error bound including the sum over residue classes.
For any fixed $v$, as $b$ varies the allowed progressions in the
coefficient of $v$ are disjoint and together form a single progression
of step one. This remains true after a common translation by $-u$.
Thus the sum of the actual counts and of the shifted counts over $b$
is $O(H_1^3)$, uniformly in $u$. For centred $|u|>Y^{-\alpha}$ the
normalized mass of the kernel is $O(mY^\alpha/K)$ by a geometric sum.
The contribution of this range to the error is
$O(Y^2 H_1^9Y^{-\alpha})$.

For $|u|\le Y^{-\alpha}$ compare the actual complement
$w=t v+Dv^\perp/\|v\|^2$ with $(t-u)v$ for each lift $t$ separately.
If either test is nonzero, both columns are $O(YH)$ in norm
and the two second columns differ by $O(HY^{1-\alpha})$.
A change forces an actual integral pair of determinant $D$
within $O(H^2Y^{1-\alpha})$ in the value of some defining linear
form of its threshold. Ignore zero normals. This counts an actual
pair even when only the substituted test was nonzero.

For completeness, the number of such pairs at a single value of
a nonzero integral normal of height at most $H$ is
$O(H^2Y^{1+o(1)})$, as in \cite[Section 5.6]{L}. After permutations
write $x_1x_4-x_2x_3=\pm D$ and
$b_1x_1+b_2x_2+b_3x_3+b_4x_4=l$ with $b_1\ne0$. Then
\[
 (b_1x_2+b_3x_4)(b_1x_3+b_2x_4)
   =b_1l x_4-(b_1 b_4-b_2 b_3)x_4^2\mp b_1^2 D .
\]
For fixed $x_4$ a nonzero product gives $Y^{o(1)}$ possibilities by
the divisor bound. For zero product $x_4\mid b_1^2D$, leaving
$Y^{o(1)}$ choices and $O(H^2Y)$ values of the free factor.
The total near-boundary error is therefore
$O_J(H^4Y^{2-\alpha+o(1)})$.

\subsubsection*{Unfolding the Fourier coefficients}
The replacement has the exact expansion
\[
 \sum_{|h|<K}(1-|h|/K)e(h\theta_b(v)/m)
 \frac1m\int_{\R}\ind_{\mathcal Z}(v,tv)e(-ht/m)\,\dd t.
\]
For each $t$, the slice $\Omega_t=\{v:(v,tv)\in\mathcal Z\}$ is
an intersection of a bounded number of half-planes and satisfies
the support restrictions in Proposition~\ref{nonzero}.
Use that proposition inside the integral, summing trivially over
at most $m^4$ pairs of residue classes, to bound the nonzero modes by
\[
 \ll_J K m^3 H_1^3\,Y^2H^5P^{-1/512}
 \ll Y^2 H_1^{16} Y^{2\alpha-1/2560}.
\]

\subsubsection*{The zero mode}
For this mode the coefficient of $\ind_{\Omega_t}$ is the periodic weight
\[
 W_0(v)=\frac{\ind_{\gcd(v_1,v_2,m)=1}}{m}
     \sum_{\substack{b\bmod m\\\det(v,b)=D\bmod m}}
                     w_0(v\bmod m,b).
\]
It is one-bounded since there are $m$ compatible classes. Its
Fourier $\ell^1$ norm on $(\Z/m\Z)^2$ is at most $m$ by Parseval.
For each slice use M\"obius inversion for primitivity and truncate
at $U$. Terms with common divisor $d>U$ cost
$O(R_v^2/U)$ by counting multiples in the box, using $v\ne0$.
For $d\le U$ keep both divisibilities as congruences.
Impose also the integrality of each $\lambda_i(v)$ and
$|\lambda_i(v)|<p_0/2$. All denominators are units modulo $p_0$,
and the four forms remain pairwise independent there since the nonzero
determinant numerators have size at most $2H^4$.

The real inequalities defining a slice may be replaced on the integer
box by inequalities with integral coefficients and thresholds of size
$Y^{O(1)}$, uniformly in $t$. Here is a justification. For a
nonconstant classification of finitely many integer points by a
half-plane, translate the bounding line slightly to make the separation
strict. Choose real coefficients $(a,b,d)$ of $av_1+bv_2+d$ with
the prescribed signs and absolute values at least one at these points.
The set of such triples is a polyhedron with no lines, since the
full integer box affinely spans the plane. It has a vertex given by
three independent active constraints. Cramer's rule and clearing
denominators give the assertion. Constant classifications are immediate.

Partition the box into $O((1+R_v/p_0)^2)$ rectangles with at most
$p_0$ integer points on each side. Each congruence costs one in
Fourier $\ell^1$. Each linear inequality is an interval test on an
integral form of size $Y^{O(1)}$. Expand on a cyclic group of more
than twice that size at cost $O(\log Y)$. A real additive character
cut to one side interval, viewed on $\F_{p_0}$ by reduction of the
integer points, has Fourier $\ell^1$ norm $O(\log p_0)$ by the
geometric sum. Thus the remaining complete sums have four functions
of linear forms and an additive character. Resolve the character
along the third and fourth forms. For the resulting averages we have
\begin{equation}\label{twoU}
 \left|\E_v\prod_{i=1}^4 f_i(\lambda_i(v))\right|
 \le \|f_1\|_{U^3}\|f_2\|_{U^3}.
\end{equation}
In fact, take a nonzero vector $w$ in the fourth kernel and average
the product over translations $v\mapsto v+s w$. Cauchy--Schwarz
in $v$ removes the fourth function. Expanding the square and
translating back bounds the square of the average by
\[
 \E_h\left|\E_v\prod_{i=1}^3
        \Delta_{h\lambda_i(w)}f_i(\lambda_i(v))\right|.
\]
The inner expression is a Fourier sum over three frequencies on
one line, each coordinate of that line a nonzero multiple of the
parameter. H\"older with exponents $4,4,2$ bounds it by the two
$U^2$ norms of the first two differences, using the $L^2$ bound
one for the third. Apply H\"older in $h$ and use
$\E_h\|\Delta_h f_i\|_{U^2}^4=\|f_i\|_{U^3}^8$.
This proves \eqref{twoU}. Thus each complete sum is bounded by
$p_0^2Y^{-c}$. 
Summing the rectangles costs
$O((p_0+R_v)^2)$ in place of $p_0^2$.
The length of the $t$ integral is $O(W_1/R_v)$. Hence the zero
mode is at most
\[
 Y^{o(1)}\,\frac{W_1}{R_v}
     \left(\frac{R_v^2}{U}+mU(p_0+R_v)^2Y^{-c}\right).
\]
By \eqref{height}, $P\ge Y^{1/5}$ and $H_1\le Y^{8\cdot10^{-6}}$,
both boundary errors and the nonzero modes are
$O(Y^{2-2\cdot10^{-5}})$ even after summing over contents.
This proves Proposition~\ref{columnprop}. \hfill$\square$

\section{A dense graph with a moving frequency constraint}\label{graph}
The following argument exploits the fact that only one Fourier
frequency has to be chosen for each additive shift in a mixed
third-order cube. All constants in this section can depend on the
fixed bound $C_0$ in Lemma~\ref{dense}.

\begin{lem}[Linear recurrence]\label{linearrec}
Let $\mathcal S$ be a set of at least $dM$ integers in an interval of
length at most $C M$, with fixed $C\ge1$, $0<d\le1$ and $dM\to\infty$.
If $\|\alpha s+\beta\|_{\T}\le E$ on $\mathcal S$ and $E=o(d)$,
there is a reduced fraction $a/q$, $1\le q\ll_C d^{-1}$, with
\[
                 |\alpha-a/q|\ll_C E/(qdM).
\]
Moreover $\mathcal S$ lies in one residue class modulo $q$.
\end{lem}
\begin{proof}
By Dirichlet approximation choose $q\le\lceil 16CM\rceil$
with $|\alpha-a/q|\le1/(16CMq)$. The residues $as/q$ on the
circle are in an arc of length at most $2E+1/(8q)$, so at most
$O(1+qE)$ classes occur. Each contains $O_C(M/q)$ integers
in the interval. Thus $d\ll_C 1/q+E$ and $q\ll_C 1/d$.
It follows that $qE=o(1)$, so only one class occurs.
On this class the variation of $(\alpha-a/q)s$ is at most $1/(16q)$,
and the original constraint then bounds the variation by $2E$.
The two extreme points have distance $\gg qdM$, as desired.
\end{proof}

\begin{lem}[Quadratic coefficient]\label{quadrec}
Under the same size assumptions, if
$\|\alpha s^2+\beta s+\gamma_0\|_{\T}\le E$ for $s\in\mathcal S$,
$E=o(d^7)$ and $d^2M\to\infty$, then there is a fraction $a/Q$
with $1\le Q\ll d^{-3}$ and
\[
 |\alpha-a/Q|\ll E/(d^3 M^2).
\]
\end{lem}
\begin{proof}
There exist two positive differences $h,H'$ with
$h\ll d^{-1}$, $H'\gg dM$, each occurring at least
$\gg d^2 M$ times in $\mathcal S$. For the first take consecutive
gaps, at least half of which are $O(1/d)$, and pigeonhole.
For the second take pairs in the first and last quarters of the
ordered set and pigeonhole over $O(M)$ differences.
For either $j=h,H'$ the difference polynomial has linear coefficient
$2j\alpha$. Lemma~\ref{linearrec} gives
\[
 |2j\alpha-b_j/q_j|\ll E/(d^2 M),\qquad q_j\ll d^{-2}.
\]
The approximation from $h$ has the form $a/Q=b_h/(2h q_h)$
with $Q\ll d^{-3}$. The distance from $2H'a/Q$ to $b_{H'}/q_{H'}$
is $O(E/d^2)$. Distinct such fractions have separation
$\gg d^5$. Since $E=o(d^7)$, they agree. The long difference
therefore proves the claimed accuracy.
\end{proof}

\begin{lem}[Labels on a quadratic sublevel set]\label{labelcount}
Let $\mathcal S\subset[1,4M]\cap\Z$ contain at least $dM$ points,
$0<d\le1$, $d^3M\to\infty$, and suppose
\[
        \|\alpha s^2+\beta s+\gamma_0\|_{\T}\le E=o(d^7)
                          \qquad(s\in\mathcal S).
\]
Let $t$ be a positive integer and suppose the labels $g(s)$ lie in
$p^{-1}\Z/\Z$ and satisfy
$\|t g(s)-\alpha s-\beta_1\|_{\T}\le E/M$.
Then the number of distinct labels is
\begin{equation}\label{labelbound}
           \ll M^{o(1)} d^{-1}(t+p E/M).
\end{equation}
\end{lem}
\begin{proof}
By Lemma~\ref{quadrec}, write $\alpha=a/Q+\alpha_1$ with
$(a,Q)=1$, $Q\ll d^{-3}$ and $|\alpha_1|M^2\ll E/d^3$.
Multiplying the quadratic constraint by $Q$ gives
$\|Q\beta s+Q\gamma_0\|_{\T}\ll E/d^6=o(d)$.
By Lemma~\ref{linearrec}, $\beta=b/(qQ)+\beta_2$ where
$(b,q)=1$, $q\ll1/d$, $|\beta_2|M\ll E/d^4$ and the set
is in one class modulo $q$. Indeed the error before applying the lemma is at most
$Q(E+16M^2|\alpha_1|)\ll QE/d^3$, so that
$Q|\beta_2|M\ll QE/(q d^4)$.

For $s,s'$ in the set, the difference of the rational parts
$a s^2/Q+b s/(qQ)$ belongs to $Q^{-1}\Z$. Its distance to
an integer is $O(E/d^4)=o(1/Q)$, so the rational part is
constant modulo one. Also $\alpha_1 s^2+\beta_2s+\gamma_0$
has variation $o(1)$ and belongs to a single interval of length
$2E$ on $\mathcal S$.

Fix $s_0\in\mathcal S$. Writing $s=s_0+qn$, we get
\[
       a q^2 n^2+(2a q s_0+b)n\equiv0\pmod Q.
\]
For a prime $r$ dividing $q$ the second factor after extracting
$n$ is a unit at $r$. At every other prime dividing $Q$ the
quadratic coefficient is a unit. A monic quadratic modulo $r^k$
has at most two root classes modulo $r^{\lceil k/2\rceil}$.
Indeed, interpolating at three roots in distinct classes forces
the leading coefficient to be divisible by $r$, since the two
denominator factors have total valuation below $k$.
Thus the number $D$ of classes of $s$ modulo $qQ$ on
$\mathcal S$ is at most $2^{\omega(Q)}\sqrt Q$, where $\omega$
counts distinct prime factors.

The preimage of the real interval of length $2E$ under the
residual quadratic, intersected with $[1,4M]$, consists of at
most two intervals. Write $J$ for the length of the larger one.
As $D=o(dM)$, counting points in the $D$ classes gives
\[
      dM\ll D(J/(qQ)+1),\qquad J\gg dM qQ/D .
\]
Here $D=o(dM)$ follows from $D\le2^{\omega(Q)}\sqrt Q$ and
$Q\ll d^{-3}$, using $2^{\omega(Q)}\ll Q^{1/6}$.
In particular $D^2\le M^{o(1)}Q$ and $D\ll M^{o(1)}/d$,
the latter by $J\le4M$. Taking a second difference across the
larger real interval gives $|\alpha_1|\ll E/J^2$. Thus on
each interval and in each class, $t g(s)$ lies in an arc of
length $O(E/J)$, since $as/Q$ is fixed modulo one.
Lifting by $t$ gives $O(t+pE/J)$ grid points per class and
interval. The conclusion follows from
$D/J\ll D^2/(dM qQ)\ll M^{o(1)}/(dM)$.
\end{proof}

\begin{lem}[Repeated labels]\label{dense}
Let $X=MN$, $X^{0.3}\le M\le N$, and let $4000X<p<8000X$ be prime.
Consider a bipartite graph on two sets of integers in $[1,4M]$
with at least $\rho M^2$ edges, where
$X^{-0.001}\le \rho\le1$ and $\rho=o(1)$.
Give its left and right vertices labels $f(r),g(s)$ in
$p^{-1}\Z/\Z$. Suppose there is a common $b\in\T$ such that
\begin{equation}\label{edge}
 \|(s-r)(g(s)-f(r))-b\|_{\T}\le C_0/N
                 \qquad\text{on all edges}.
\end{equation}
Then at least $\rho^{15} M^2 X^{-o(1)}$ ordered pairs of distinct right
vertices have equal labels.
\end{lem}
\begin{proof}
\emph{Three left vertices.}
Partition the left interval into blocks of lengths comparable to
$W=\rho^4 M$. Some block has $\gg\rho WM$ edges by averaging.
After discarding right vertices of degree less than $c_0\rho W$
in this block, for a sufficiently small constant $c_0>0$, the
remaining degrees $d_s$ still sum to $\gg\rho WM$.
For each surviving vertex at least $d_s/2$ consecutive positive gaps
in its neighbours are $O(1/\rho)$. For each such pair $r_0,r_1$,
at least a constant times $d_s$ further neighbours $r_2$ have
$|r_2-r_0|\gg\rho W$ by counting integers in a short interval.
We get $\gg\sum_s d_s^2\gg\rho^2 W^2 M$ incidences of triples
with right vertices. At most $O(W^2/\rho)$ triples are possible.
Thus there is a fixed triple with
\[
 1\le t=r_1-r_0\ll\rho^{-1},\qquad
 \rho^5M\ll |l|=|r_2-r_0|\ll\rho^4 M
\]
and a common neighbourhood $\mathcal S$ of size $\gg\rho^3 M$.

\emph{An affine formula at precision $1/(MN)$.}
Subtract the edge at $r_0$ from each of the other two edges.
For real affine functions $P_1,P_2$ this yields
\[
  t g(s)=P_1(s)+e_1(s),\qquad
  l g(s)=P_2(s)+e_2(s) \pmod1,
       \qquad |e_i(s)|\ll 1/N .
\]
For instance $P_1(s)=(s-r_0)f(r_0)-(s-r_1)f(r_1)$ with fixed
real lifts. The affine polynomial $lP_1-tP_2$ thus lies within
$O(|l|/N)$ of an integer on $\mathcal S$. Apply
Lemma~\ref{linearrec} with $d\asymp\rho^3$. Its error condition
holds since $|l|/N\ll\rho^4=o(\rho^3)$. Replacing its slope by
the rational given there changes its variation on $\mathcal S$
by $O(|l|/(\rho^3 N))=o(1)$, and the rational slope times $s$
is constant modulo one on this set. Consequently the centred
representative of $lP_1(s)-tP_2(s)$ on $\mathcal S$ is a single
real affine function $P_3(s)$. Indeed it equals $te_2(s)-le_1(s)$,
which is $o(1)$, and after the residue is fixed the remaining
variation is $o(1)$, so the integer ambiguity cannot change.

Substitution for $e_1(s)$ now gives
\begin{equation}\label{affinefine}
  t g(s)=\alpha s+\beta+O(t/(|l|N))\pmod1,\qquad
                    \alpha s+\beta=P_1(s)-P_3(s)/l .
\end{equation}
The gain in precision comes from the long gap $l$.

\emph{Counting the possible labels.}
Multiply \eqref{edge} at $r_0$ by $t$ and use \eqref{affinefine}.
The polynomial $(s-r_0)(\alpha s+\beta-t f(r_0))-tb$
is within $E=C_2tM/(|l|N)$ of an integer on $\mathcal S$,
where $C_2$ is a sufficiently large fixed constant. The error
in \eqref{affinefine} is at most $E/M$. Here $E\ll\rho^{-6}/N$,
so $E=o(d^7)$ and $d^3M\to\infty$ for $d\asymp\rho^3$.
Apply Lemma~\ref{labelcount}. Since $p\asymp MN$, the number
of labels is at most
\[
       X^{o(1)}\rho^{-3} (t+p E/M)
       \ll X^{o(1)}\rho^{-9}.
\]
Cauchy--Schwarz gives at least $\rho^{15} M^2 X^{-o(1)}$
equal-label pairs. The diagonal is negligible since
$\rho^{15}M\ge X^{0.285}$.
\end{proof}

\section{A direct bound for the mixed cube}\label{mixed}
For functions $C,F$ on $\F_p$ define
\[
 \mathcal U(C;F)=
 \E_{x,h_1,h_2,h_3} C(x)
 \prod_{0\ne\omega\in\{0,1\}^3}\C^{|\omega|}F(x+\omega\cdot h).
\]
Thus $\mathcal U(F;F)=\|F\|_{U^3}^8$.

\begin{prop}[Mixed cube]\label{direct}
Let $X=MN$, $X^{0.3}\le M\le N$, and let $p$ be a prime in
$(4000X,8000X)$. Let $a_m,b_n,F$ be one-bounded and put
\[
 C(x)=\sum_{\substack{m\sim M,\ n\sim N\\mn=x\bmod p}}a_m b_n .
\]
Put $\sigma=0.000136$ and $u=0.00242$.
If $\|F\|_{U^2}\le X^{-u}$, then
$|\mathcal U(C;F)|\ll X^{-\sigma}+X^{-\sigma/2}\|F\|_{U^3}^4$.
\end{prop}
\begin{proof}
For $h\in\F_p$ set
\[
 A_h(x)=C(x)\ov{F(x+h)},\qquad B_h(x)=F(x)\ov{F(x+h)}.
\]
Fixing the last cube direction and using Fourier inversion in the other
two gives exactly
\begin{equation}\label{cubicFourier}
 \mathcal U(C;F)=
 \E_h\sum_\xi \wh A_h(\xi)\ov{\wh B_h(\xi)}|\wh B_h(\xi)|^2.
\end{equation}
Since $p>4X$ the divisor bound gives $\|C\|_\infty\le X^{o(1)}$.
Discard terms with $|\wh B_h(\xi)|<\Delta$, where
$\Delta=X^{-\sigma}/(2\max(1,\|C\|_\infty))$.
Their total is at most $X^{-\sigma}/2$ by Parseval and
Cauchy--Schwarz. For each $h$ with a retained term choose a frequency $\xi(h)$
maximizing $|\wh A_h(\xi)|$ among the retained frequencies.
Let $\mathcal H$ be the set of these rows and extend $\xi(h)$
arbitrarily outside it. Set
\[
       \mathcal E=\E_h\ind_{\mathcal H}(h)|\wh A_h(\xi(h))|^2.
\]
By Cauchy--Schwarz on each row,
$(\sum_\xi|\wh B_h(\xi)|^3)^2\le\sum_\xi|\wh B_h(\xi)|^4$.
Averaging this last quantity gives $\|F\|_{U^3}^8$. Hence
\[
 |\mathcal U(C;F)|\le X^{-\sigma}/2
                         +\mathcal E^{1/2}\|F\|_{U^3}^4 .
\]
We show that $\mathcal E<X^{-\sigma}$ for large $X$.
Suppose to the contrary that $\mathcal E\ge X^{-\sigma}$
for arbitrarily large $X$.

For each fixed $\zeta$ Parseval gives
\[
 \E_h|\wh B_h(\zeta)|^2
 =\sum_\alpha |\wh F(\alpha)|^2|\wh F(\alpha-\zeta)|^2
 \le\|F\|_{U^2}^4 .
\]
In particular the selected frequencies satisfy the upper bound
\begin{equation}\label{anticollision}
 \max_{\zeta}\pr_h(h\in\mathcal H,\ \xi(h)=\zeta)
 \le X^{-4u+2\sigma+o(1)}.
\end{equation}

\subsubsection*{From the convolution to a frequency constraint}
Taking $c_h=\ind_{\mathcal H}(h)\ov{\wh A_h(\xi(h))}$,
we have $\E_h|c_h|^2=\mathcal E$ and exactly
\[
 \mathcal E=\frac1p\sum_{m\sim M,n\sim N}
       a_m b_n \E_h c_h\,\ov{F(h+mn)}e_p(-mn\xi(h)).
\]
Cauchy--Schwarz in $(m,h)$, with the support kept on the
second side too, gives after cancellation of $\mathcal E$
\[
 X^{-\sigma}\le\mathcal E\ll
 \E_m \E_h\ind_{\mathcal H}(h)
 \left|\frac1N\sum_n b_n\ov{F(h+mn)} e_p(-mn\xi(h))\right|^2 .
\]

Write the two indices in the square as $n+k,n$
and extend $b_n$ by zero. For $z\in\F_p$ put
\[
 T_z(x)=\ov{F(x+z)}F(x),\qquad
 \chi_z(h)=\ind_{\mathcal H}(h)e_p(z\xi(h)),\quad
 W_k(t)=\frac1N\sum_n b_{n+k}\ov{b_n}e(nt).
\]
Here $\chi_z$ is just a phase with a support restriction.
The average in $h$ after squaring is
$\E_h T_{mk}(h+mn)\ov{\chi_{mk}(h)}$. Thus
\[
 X^{-\sigma}\ll
 \E_{m\sim M,\ |k|\le2N}
 \abs{\sum_{\lambda\in\F_p}\wh T_{mk}(\lambda)
       \ov{\wh\chi_{mk}(\lambda)}W_k(m\lambda/p)}.
\]
Since $\sum_\lambda|\wh T_z(\lambda)|^2\le1$,
another Cauchy--Schwarz gives
\begin{equation}\label{windowaverage}
 X^{-2\sigma}\ll \E_{m,k}
             \sum_\lambda |\wh\chi_{mk}(\lambda)|^2|W_k(m\lambda/p)|^2.
\end{equation}
Expand $|W_k(t)|^2=N^{-1}\sum_{|v|\le2N} w_{k,v}e(vt)$,
where $|w_{k,v}|\ll1$ and the weights are independent of $m$.
The exact Fourier identity
\[
 \sum_\lambda |\wh\chi_{mk}(\lambda)|^2 e_p(mv\lambda)
 =
 \E_h\ind_{\mathcal H}(h)\ind_{\mathcal H}(h+mv)
      e_p\big(km(\xi(h+mv)-\xi(h))\big)
\]
is the point of keeping this side of Cauchy--Schwarz in
\eqref{windowaverage}. For fixed $v$, let $\mu_v$ be the measure
of mass at most one on $\T$ obtained by taking uniform $m\sim M,h$
with both indicators, and mapping them to
\[
               m(\xi(h+mv)-\xi(h))/p\pmod1.
\]
We do not renormalize after the restriction. Taking absolute values
after the $m$ average in \eqref{windowaverage} and squaring gives
\begin{equation}\label{massFourier}
 X^{-4\sigma}\ll \E_{|v|\le2N,\,|k|\le2N}|\wh\mu_v(k)|^2 .
\end{equation}

For any such positive measure $\mu$,
\[
 \E_{|k|\le2N}|\wh\mu(k)|^2\ll
       \sup_b\mu(\{t:\|t-b\|_{\T}\le1/N\}).
\]
Indeed, majorize the normalized sum by a constant times
$\frac1J\sum_{|k|<J}(1-|k|/J)|\wh\mu(k)|^2$ with
$J=\lceil 8N\rceil$. Its kernel in two variables is bounded by
$O((1+N\|t-t'\|_{\T})^{-2})$. Partition into arcs of length
$1/N$ and sum the inverse squares. Choose a maximizing centre
$b_v$ for each $\mu_v$. We conclude from \eqref{massFourier} that
a proportion $\gg X^{-4\sigma}$ of $(v,m,h)$ have both labels
defined and
\begin{equation}\label{edgeevent}
 \|m(\xi(h+mv)-\xi(h))/p-b_v\|_{\T}\le1/N.
\end{equation}

\subsubsection*{From the graph to collisions}
Introduce an independent uniform integer $1\le r\le M$, write
$h=a+rv$ and $s=r+m$. For each $a\in\F_p$, $|v|\le2N$,
use the graph with these $r,s$, constrained by $s-r\sim M$,
with vertices on the two sides restricted by
$a+rv,a+sv\in\mathcal H$, respectively. The edges are
\eqref{edgeevent}. Give the vertices labels
$\xi(a+rv)/p$ and $\xi(a+sv)/p$. The average number of edges
over $(a,v)$ is $\gg X^{-4\sigma}M^2$. Removing $v=0$ is harmless.
For a sufficiently small absolute $c_1>0$ put
$\rho=c_1 X^{-4\sigma}$. Since there are $O(M^2)$ possible edges,
a proportion $\gg\rho$ of $(a,v)$ with $v\ne0$ have at least
$\rho M^2$ edges. Lemma~\ref{dense} applies, since $4\sigma<0.001$.

We obtain $\gg\rho^{16}pNM^2 X^{-o(1)}$ tuples $(a,v,s,s')$, $s\ne s'$,
such that $h_1=a+sv,h_2=a+s'v$ are in $\mathcal H$ and have
the same selected frequency. For each fixed pair $(h_1,h_2)$ the
nonzero integer $(s-s')v$ has size at most $8MN<p/2$ and is fixed
by its residue. The divisor bound gives $X^{o(1)}$ choices of
$(s-s',v)$, and $O(M)$ choices of $s$, after which $a$ is fixed.
Consequently two independent uniform elements of $\F_p$ give a
collision on $\mathcal H$ with probability at least
$X^{-64\sigma-o(1)}$, since $MN\asymp p$.
This contradicts \eqref{anticollision}, because the collision
probability is at most the largest atom and
\[
             66\sigma=0.008976 < 0.00968=4u .
\]
\end{proof}

\section{Third-order uniformity of the remainder}\label{model}
We give the quantitative adjustments to the convolution model.
Only order three is needed. Let $X=MN$, $M,N\ge X^{0.3}$,
$4000X<p<8000X$ prime, and let $C$ be the preceding convolution
with divisor-bounded weights (bounded by a fixed power of the divisor
function). Interchange the two lengths in Proposition~\ref{direct}
if needed. We adapt the model of \cite[Sections 6--8]{L} by taking
\begin{equation}\label{modelpars}
 s=3,\quad \gamma=0.3,\quad b_0=0.01,\quad
 R=X^{b_0},\qquad T=R^{3/2},\qquad Z=X^{0.00162}.
\end{equation}
This exceeds the range for $b_0$ imposed in (36) there.

\subsubsection*{The convolution model}
Choose smooth functions $\Psi,\Phi$ supported in $(1/2,5),(-1,1)$
respectively, one-bounded with $\Psi=1$ on $[1,4]$, $\Phi(0)=1$.
Let $\mathcal K_T(w)=\int_{-T}^T\Phi(t/T)e(tw)\,\dd t$.
For $n>0$ the model (37) of \cite{L} is
\[
 G(n)=\Psi(n/X)\sum_{k\le R}\sum_{y\ge1}
        \frac{C(y)}{y}\,\mathfrak c_k(n-y)\mathcal K_T(\log(n/y)),
 \qquad
 \mathfrak c_k(z)=\sum_{\substack{h\bmod k\\(h,k)=1}}e(hz/k),
\]
and $G(n)=0$ for $n\le0$. We view $F=C-G$ on $\F_p$.
We prove the analogues of (38) and Lemma 6.3 of \cite{L}, namely
\begin{equation}\label{modelprops}
 \|G\|_\infty\le X^{o(1)},\qquad
 \sup_{\theta\in\T}\left|\sum_n F(n)e(n\theta)\right|
                         \le X^{1+o(1)}R^{-1/2},
\end{equation}
and the expansion
\begin{align}
 G(n)&=\Psi(n/X)\sum_{\substack{l\le R\\l\mid n}}
   \sum_{\substack{\chi\ {\rm primitive}\bmod d\\ld\le R}}
   \int_{-T}^T B_{l,\chi}(t)\chi(n/l)e(t\log n)\,\dd t,
     \label{expansion}\\
 \max_l \sum_{\substack{\chi\ {\rm primitive}\bmod d\\ld\le R}}
    \int_{-T}^T |B_{l,\chi}(t)|\,\dd t&\le X^{o(1)}.\nonumber
\end{align}
The sum includes conductor one.

\subsection{Fourier approximation and multiplicative expansion}
We give the argument in this range explicitly, following
\cite[Section 6]{L}. In particular we will use \eqref{modelprops}
and \eqref{expansion} without assuming (36) there.

\subsubsection*{Additive approximation}
Write $\mathcal K=\mathcal K_1$, so
$\mathcal K_T(w)=T\mathcal K(Tw)$ and $\int\mathcal K=1$.
For $X\le y\le4X$ set
\[
 E_y(\theta)=\frac{1}{y}\int_0^\infty
    \Psi(v/X)\mathcal K_T(\log(v/y)) e(\theta(y-v))\,\dd v .
\]
Uniformly in $y$, $E_y(\theta)\ll_B(1+X|\theta|/T)^{-B}$
for any fixed $B$, by integration by parts. The $B$-th derivative
in $v$ of the weight with its factor $1/y$ has $L^1$ norm
$O_B((T/X)^B)$ by the Schwartz decay. Also
\[
 |E_y(\theta)|+y|\partial_y E_y(\theta)|\ll1,\qquad
 E_y(\theta)=1+O((1+X|\theta|)/T).
\]
Indeed, substituting $w=T\log(v/y)$ gives the integrand
$\mathcal K(w)\Psi(ye^{w/T}/X)e^{w/T}
 e(\theta y(1-e^{w/T}))$. On the oscillating factor,
$y\partial_y=T(1-e^{-w/T})\partial_w$. Integrate by parts in
$w$ and use $T|1-e^{-w/T}|\ll |w|$ on the support. The last
estimate follows by comparison with the value of the smooth
and oscillating factors at $w=0$.

Expanding the Ramanujan sum, Poisson summation in $n$ gives
\[
 \sum_n G(n)e(-n\xi)=\sum_{k\le R}\sum_{h\bmod k}^{*}
 \sum_{\theta\in\xi-h/k+\Z}\sum_y C(y)e(-y\xi)E_y(\theta),
\]
where the star requires $(h,k)=1$. At most one lift has
$|\theta|\le R^3/X$, since $2R^5<X$. The others cost
$O(X^{1+o(1)}R^{-1})$ by the decay with $B=3$ and $T=R^{3/2}$.
If $|\theta|\le2R/X$ occurs, its term differs from the transform
of $C$ by $O(X^{1+o(1)}R/T)$, which suffices.

If no such lift exists, Dirichlet approximation gives a reduced $a/d$
with $R<d\le\lfloor X/R\rfloor$ and
$|\xi-a/d|\le 1/(d\lfloor X/R\rfloor)$. For each partial sum
Cauchy--Schwarz in the $n$ variable of $mn=y$ gives
\begin{align*}
 \left|\sum_{y\le V} C(y)e(-y\xi)\right|^2
 &\ll X^{1+o(1)}\left(N+\sum_{1\le j\le2M}
                  \min(N,\|j\xi\|_{\T}^{-1})\right)\\
 &\ll X^{2+o(1)}(M^{-1}+N^{-1}+d^{-1}+d/X).
\end{align*}
For the first bound expand the square in the two $m$ variables,
using that both product cuts leave an interval in $n$.
For the second, in each block of length $d/2$ the points $j\xi$
are $1/(2d)$-separated. The last bound is $O(X^{2+o(1)}/R)$.
Partial summation with $E_y$ bounds the possible remaining lift,
proving the Fourier estimate in \eqref{modelprops}.

\subsubsection*{Mass of the multiplicative expansion}
For a primitive character $\chi$ of conductor $d$ and $k=dr$, put
\[
 S_{k,\chi}(n)=\sum_{h\bmod k}^*\chi(h)e(hn/k).
\]
Orthogonality gives
\[
 \mathfrak c_k(n-y)=\frac1{\varphi(k)}
 \sum_{dr=k}\sum_{\chi\bmod d}^{*}
            S_{k,\chi}(n)\ov{S_{k,\chi}(y)},
\]
where a star on a character sum means primitive. By M\"obius inversion
of $(h,r)=1$ and the primitive Gauss sum identity,
\[
 S_{dr,\chi}(n)=\tau(\chi)\sum_{l\mid(r,n)}
       l\mu(r/l)\chi(r/l)\ov{\chi(n/l)},\qquad
                       |\tau(\chi)|^2=d .
\]
Here $\tau(\chi)$ denotes the Gauss sum, including the case $d=1$.
These identities and the integral defining $\mathcal K_T$ give the
shape \eqref{expansion} after conjugating the character index.

For completeness, if $TR^2\le V\le4X$ and $a_v\ll X^{o(1)}$,
the multiplicative large sieve \cite[Theorem 7.13]{IK} gives
\begin{equation}\label{hybrid}
 \sum_{d\le R}\sum_{\chi\bmod d}^*\int_{-T}^T
 \left|\sum_{v\sim V}\frac{a_v}{v}\chi(v)e(-t\log v)\right|^2\dd t
 \le X^{o(1)} .
\end{equation}
To see this, multiply the Dirichlet polynomial by the Fourier
transform of $\ind_{[0,1/(3T)]}$, of modulus $\gg1/T$ on this
range. Plancherel leaves interval sums with
$\sigma-1/(3T)\le\log v\le\sigma$, integrated in $\sigma$.
Apply the sieve on intervals of length $O(V/T)$ and integrate.
The bound is $O(T(R^2+V/T)\sum_{v\sim V}|a_v/v|^2)$, as claimed.

In the expansion for a fixed $l$, the absolute mass to be bounded
is at most
\[
 \sum_{\substack{r\le R\\l\mid r}}\sum_{e\mid r}
 \sum_{d\le R/r}\frac{d l e}{\varphi(dr)}
 \sum_{\chi\bmod d}^*\int_{-T}^T
  \left|\sum_{e\mid y}\frac{C(y)}y\chi(y/e)e(-t\log y)\right|\dd t .
\]
For $y=mn$, take $e_1=(e,m)$ and $e_2=e/e_1$.
Write $m=e_1 m'$, $n=e_2 n'$ with $(m',e_2)=1$.
The inner sum factors into a sum of products of two polynomials
as in \eqref{hybrid} with the common factor $e(-t\log e)/e$.
Both reduced lengths are at least $X^{0.3}/R\ge TR^2$.
Cauchy--Schwarz and \eqref{hybrid} bound the summed and integrated
absolute value by $X^{o(1)}/e$ for fixed $e,r$.
Since $d/\varphi(dr)\le X^{o(1)}/r$, the total is at most
$X^{o(1)}\sum_{r\le R,l\mid r}(l/r)\tau(r)\le X^{o(1)}$.
This proves the mass bound and hence the supremum estimate by
summing over divisors of each $n$.

\subsection{Large parameters in the model}
In particular Parseval gives
\[
 \|F\|_{U^2}^4\le\|\wh F\|_\infty^2\|F\|_2^2\le X^{o(1)}R^{-1}.
\]
Split \eqref{expansion} at $\max(d,|t|)=Z$ into $G_{\rm lo}$ below
the threshold and $G_{\rm hi}$ at or above it.

\begin{lem}[Local estimate at order three]\label{localchar}
For $\chi$ primitive modulo $d$ one has
$\|\chi\|_{U^3(\Z/d\Z)}\ll d^{-1/24+o(1)}$.
\end{lem}
\begin{proof}
By the Chinese remainder theorem it suffices to work modulo
$p_1^a\parallel d$. Write $l=p_1$ in this proof.
At $a=1$, outside $O(1/l)$ of the increment triples the eight shifts
are distinct. The Weil bound \cite[Theorem 5.41]{LN} gives
$O(l^{-1/2})$ for the normalized sum over the base, since the product
polynomial has a simple root (replace the conjugates by the
order-minus-one power), as in \cite[Lemma 7.2]{L}.

For $a\ge2$ put $k=\lfloor a/2\rfloor$. The restriction
$\chi(1+l^{a-k}z)=e(uz/l^k)$ has $l\nmid u$ by primitivity.
For $D_h(x)=\chi(x+h)\ov{\chi(x)}$ average a Fourier coefficient
at $\xi$ over translations of $x$ by $l^{a-k}z$.
A contributing $x$ has $x,x+h$ units, and the average vanishes unless
\[
                  \xi x(x+h)\equiv -u h\pmod {l^k}.
\]
For $v=v_l(h)<k$ this requires $v_l(\xi)=v$ and, on dividing by
$l^v$, gives a monic quadratic after multiplication by a unit,
modulo $l^{k-v}$. Its roots occupy at most two classes modulo
$l^{\lceil(k-v)/2\rceil}$. Otherwise Lagrange interpolation at
three roots in distinct classes would make the leading coefficient
divisible by $l$, since the two denominator factors have total
valuation at most $2(\lceil(k-v)/2\rceil-1)<k-v$.
This also covers $l=2$. Therefore
\[
 \sum_\xi|\wh D_h(\xi)|^4\le\|\wh D_h\|_\infty^2
 \le 4 l^{-(k-v)_+},
\]
using the trivial bound for $v\ge k$ and $v_l(0)=\infty$.
Averaging over $h$ gives $O((k+1)l^{-k})$ for the eighth power
of the $U^3$ norm. Since $k\ge a/3$, multiplication over prime
powers and the divisor bound give the result.
\end{proof}

\begin{lem}[Large conductors and frequencies]\label{large}
With \eqref{modelpars}, $\|G_{\rm hi}\|_{U^3(\F_p)}
\ll X^{o(1)} Z^{-1/96}$.
\end{lem}
\begin{proof}
We use the separation of local and real variables of \cite[Section 7.2]{L}
and give the changed estimate on the local side. Expand the eight
vertices in \eqref{expansion}, with parameters $(l_\omega,d_\omega,
\chi_\omega,t_\omega)$. Put $L_\omega=x+\omega\cdot h$ and
$P=\prod_\omega l_\omega d_\omega\le R^8$. There is no wrap on
the support. Split the four cube variables into residue classes
modulo $P$. Up to bounded global factors, the main term for fixed
parameters is the product of the complete local cube average of
\[
       F_\omega(y)=\ind_{l_\omega\mid y}
                       \chi_\omega(y/l_\omega)
\]
and the real cube integral of $\Psi(y)e(t_\omega\log y)$, with the
usual conjugations. Indeed comparison of the rescaled sum to the
integral costs $O(P(1+T)/X)$ by the first derivative bound.
Summed with the coefficient masses, this is
$O(X^{-1+o(1)}R^{16}(1+T))\ll X^{-1/2}$.

Write $\rho(\mathbf l)$ for the density of the divisibilities
$l_\omega\mid L_\omega$. To separate the characters use the
least common multiple, setting
\[
 J=\lcm_\omega l_\omega,\qquad
 b_\omega=J/l_\omega,\qquad g_\omega=(d_\omega,b_\omega).
\]
Condition on the four variables modulo $J$, subject to these
divisibilities. In the remaining average the $\omega$-th
character becomes $\chi_\omega(v_\omega+b_\omega z)$ for a
fixed integer $v_\omega$, evaluated at the new linear form
$z=x'+\omega\cdot h'$. Its period divides $P/J$ since
$d_\omega\mid P/J$. By Gowers--Cauchy--Schwarz we may take the
product of the eight $U^3$ norms on $\Z/(P/J)\Z$.

For one such norm suppress the subscript $\omega$. As in
\cite[Lemma 7.3]{L}, the eighth power equals
$g^4\|\chi\,\ind_{\,\cdot\,\equiv v\bmod g}\|_{U^3(\Z/d\Z)}^8$,
by conditioning a uniform cube on its base and three increments
modulo $g$. The indicator has Fourier $\ell^1$ norm one.
Lemma~\ref{localchar}, modulation invariance and the trivial bound
therefore give
\[
 \|\chi(v+b\,\cdot)\|_{U^3}
 \le X^{o(1)}\min(1,g^{1/2}d^{-1/24})
 \le X^{o(1)}g^{1/8}d^{-1/96}.
\]
The corresponding real norm is $O((1+|t|)^{-1/48})$,
using Lebesgue integrals in the definition, as in
\cite[Lemma 7.4]{L}. Indeed in the eighth power the region with
some $|h_i|\le |t|^{-1/6}$ has volume $O(|t|^{-1/6})$ for
$|t|\ge2$. Elsewhere the derivative in the base variable of the
alternating sum of logarithms is
$6 h_1h_2h_3\int_{[0,1]^3}(x+u\cdot h)^{-4}\,\dd u$
up to sign. It is monotone on the common interval of support
and has modulus $\gg |t|^{-1/2}$, so the first derivative test
suffices. Real Gowers--Cauchy--Schwarz applies to all eight vertices.

Every vertex in the high part satisfies $\max(d_\omega,|t_\omega|)\ge Z$.
For the product of local and real integrals we thus obtain
\[
       X^{o(1)} Z^{-8/96}\rho(\mathbf l)
                  \prod_\omega g_\omega^{1/8}.
\]
We claim that, uniformly for fixed $l_0,d_0$,
\begin{equation}\label{localweight}
 \sum_{(l_\omega\le R)_{\omega\ne0}}\rho(\mathbf l)\,g_0
                        \le X^{o(1)}/l_0 .
\end{equation}
Take the four variables uniform modulo a multiple of
$\lcm(1,\ldots,\lfloor R\rfloor)$. Condition on $x$ with $l_0\mid x$.
The quotient $J/l_0$ divides
$\lcm_{\omega\ne0}l_\omega$. Majorize $g_0$ by
$\sum_{e\mid d_0}e\,\ind_{e\mid\lcm_{\omega\ne0}l_\omega}$.
For each exact prime power in $e$ choose one nonorigin vertex
whose $l_\omega$ it divides. There are at most $7^{\omega(e)}$
assignments. For a fixed assignment all the resulting prime power
divisibilities on $L_\omega$ hold with probability exactly $1/e$.
Indeed each nonzero Boolean row has a unit entry, and the assigned
prime powers are pairwise coprime.

To count the possible $l_\omega$ on this event it suffices to insert
$\prod_{\omega\ne0}\tau_R(L_\omega)$, with
$\tau_R(y)=\sum_{l\le R}\ind_{l\mid y}$. Its fixed moments are
$X^{o(1)}$ by H\"older, since each $L_\omega$ is uniform for fixed
$x$. For a single variable the $k$-th moment is bounded by
$\sum_{j\le R^k}\tau(j)^k/j$ on grouping by the least common
multiple. H\"older with any fixed large integer $A$ bounds the
expectation on the assigned event by $X^{o(1)}e^{-1+1/A}$.
Summing the weights $e$ over $e\mid d_0$ now costs at most
$X^{o(1)} R^{1/A}$. Since $A$ is arbitrary, restoring the
density $1/l_0$ proves \eqref{localweight}.

Finally use H\"older with eight equal exponents on the measure
$\rho(\mathbf l)\prod_\omega |B_{l_\omega,\chi_\omega}(t_\omega)|$
with summation and integration as in \eqref{expansion}.
For each vertex we need the first moment of $g_\omega$ on this
measure. By cube symmetry it suffices to consider the origin.
Sum the masses at the other seven vertices for fixed $\mathbf l$,
use \eqref{localweight} for fixed parameters at the origin, and
then the mass bound there and $\sum_{l_0\le R}1/l_0\ll\log X$.
This gives $X^{o(1)}$ for each required moment. The eighth power
is at most $X^{o(1)}Z^{-8/96}$, proving the lemma.
\end{proof}

\subsection{Small parameters and the norm bound}
We check the low contribution in the enlarged range, following
\cite[Section 8.3]{L}. Put $B=\|F\|_{U^3}$ and
$\mathcal M(f)=\sum_\xi \max_h|\wh{\Delta_h f}(\xi)|^2$.
For the mixed cube,
\begin{equation}\label{mixedlow}
 |\mathcal U(f;F)|\le\mathcal M(f)^{1/4}\|F\|_{U^2}B^6.
\end{equation}
Indeed, split the two opposite faces perpendicular to the last
increment. For fixed first two increments the bases of these faces
are independent. Cauchy--Schwarz in the first two increments gives
$B^8$ from the face with $F$ everywhere. Expanding the square on the
other face and using Fourier inversion on the two-dimensional
cube gives
\[
 |\mathcal U(f;F)|^2
 \le B^8 \sum_\xi \max_y|\wh{\Delta_y f}(\xi)|
                         \E_h|\wh{\Delta_h F}(\xi)|^3 .
\]
Use Cauchy--Schwarz in $h$ and then in $\xi$, with the fixed-frequency
second moment at most $\|F\|_{U^2}^4$ as in the proof of
Proposition~\ref{direct}, and fourth moments summing to $B^8$.
This proves \eqref{mixedlow}.

In $\Delta_h G_{\rm lo}$ there are just two model factors.
On a nonempty overlap take the centred lift of $h$ so the two
arguments are ordinary integers. A fixed local factor in
\eqref{expansion} is a combination of at most $d\le Z$ residue
indicators modulo $ld$. On intersecting the two indicators the
new modulus $m$ is the lcm of their moduli, hence at most $R^2$.
The archimedean weights together have variation $O(1+Z)$.
Expand each class in additive characters and sum by parts.
For fixed $m$ both divisors $l$ divide $m$, so there are
$X^{o(1)}$ possibilities before using the mass bound.
Uniformly in $h$ this gives
\[
 |\wh{\Delta_h G_{\rm lo}}(\xi)|
 \ll X^{o(1)}Z^3\sum_{m\le R^2}\frac1m
          \sum_{b\bmod m}\frac{1}{1+X\|\xi/p-b/m\|_{\T}} .
\]
Each reduced fraction of denominator $q$ carries weight
$O((\log X)/q)$. The fractions are separated by $R^{-4}\ge X^{-1}$
and the Fourier points are $1/p$ apart. Thus the positive kernel
in the display has row and column sums $O(\log X)$ on the reduced
fractions and the Fourier points. Cauchy--Schwarz with these weights
and $\sum_{q\le R^2}\varphi(q)/q^2\ll\log X$ give
$\mathcal M(G_{\rm lo})\le X^{o(1)} Z^6$.

\begin{prop}[Uniformity for the convolution]\label{normbound}
With the above choices,
\[
             \|F\|_{U^3(\F_p)}\ll X^{-1.65\cdot10^{-5}}.
\]
An interval restriction costs at most a factor $O(\log X)$.
\end{prop}
\begin{proof}
We have $\|F\|_{U^2}\ll X^{-0.00248}$ and
$\|F\|_\infty\le X^{o(1)}$. Put $B=\|F\|_{U^3}$.
Insert $C-G_{\rm lo}-G_{\rm hi}$ at the origin. For $C$ use
Proposition~\ref{direct} after dividing all weights and the seven
other functions by upper bounds $X^{o(1)}\ge1$. The normalized
function satisfies the hypothesis with $u=0.00242$. For the low
part use \eqref{mixedlow} and the preceding estimate of
$\mathcal M(G_{\rm lo})$, giving $X^{o(1)}Z^{3/2}\|F\|_{U^2}B^6$.
For the high part keep all seven powers of $B$ in the
Gowers--Cauchy--Schwarz inequality and apply Lemma~\ref{large}.
Thus
\[
 B^8\ll X^{o(1)}\left(
 X^{-0.000136}+X^{-0.000068}B^4+ X^{-0.00005}B^6
   + X^{-0.000016875} B^7 \right) .
\]
If $B>0$, divide by the power of $B$ in a largest term.
The four resulting savings in the exponent of $B$ are
$0.000017$, $0.000017$, $0.000025$ and $0.000016875$,
each strictly greater than $0.0000165$. Interval restriction follows by the
Fourier expansion of an interval and modulation invariance of $U^3$.
\end{proof}

\section{Amplification on the longer side}\label{rawsection}
The amplification originates in the work of Duke, Friedlander
and Iwaniec \cite{DFI}. We use Pouly's argument \cite{B} in Li's corrected form
\cite[Section 4]{L}. The useful extra information at the prime-counting
stage is that we can always put the convolution on the longer side.
This permits a one-sided estimate for $M/Y$ in the count
of repeated directions.
Throughout the rest of the paper $a$ is a fixed nonzero integer.
Put
\begin{equation}\label{amplpars}
 \begin{gathered}
 c=1.6\cdot10^{-5},\quad \lambda=c/32,\quad L=Y^\lambda,\quad
 E=L^{1/24},\qquad H=L^{0.09},\qquad D_*=L^{0.36}.
 \end{gathered}
\end{equation}
Here $H$ is the cutoff for gcds. For fixed $B_0>0$ assume
\begin{equation}\label{lengths}
 MN\asymp Y^2,\quad S=M/Y,\quad T=Q/Y,\quad
 1\ll S\ll E,\qquad (\log Y)^{-B_0}\ll T\ll E.
\end{equation}
We have $N\asymp Y/S$. Write $U_0=\max(1,S/T)$.
Powers of $1/T$ where needed can be absorbed into $Y^{o(1)}$.
Here $T$ is a modulus ratio, unrelated to the Mellin cutoff.

\begin{prop}[Congruence for a uniform weight]\label{raw}
Let $10M<p_0<20000M$ be prime and let $F,\xi$ be one-bounded
on $m\sim M,n\sim N$, respectively, and zero elsewhere.
If $\|F\|_{U^3(\F_{p_0})}\le Y^{-c}$, then
\[
 \mathcal S=\sum_{\substack{q\sim Q\\(q,a)=1}}
         \abs{\sum_{mn\equiv a\bmod q} F(m)\xi_n}
 \ll_{a,B_0} Y^2 L^{-1/1000}.
\]
\end{prop}
\begin{proof}
We take three squares, keeping track of the ratios in \eqref{lengths}.
\subsubsection*{The first square}
Linearize the absolute values by coefficients $\gamma_q$ of modulus
at most one, supported on $(q,a)=1$. Write $\mathcal P(n)$ for the
primes $p\sim L$ not dividing $n$ and $P(n)=|\mathcal P(n)|$.
Since $n$ has $O(\log Y)$ distinct prime divisors,
$P(n)\gg L/\log L$ uniformly. On the congruence, $(n,q)=1$.
Group the average over $\mathcal P(n)$ by $qp\bmod n$ to obtain
\[
 \mathcal S=\sum_{n\sim N}\frac{\xi_n}{P(n)}
 \sum_{h\bmod n}^* \sum_{\substack{q\sim Q,\ p\in\mathcal P(n)\\
                                   qp\equiv h\bmod n}}
 \gamma_q\sum_{\substack{m\sim M\\mn\equiv a\bmod q}}F(m).
\]
Cauchy--Schwarz in $(n,h)$ gives the first factor
$\sum_{n\sim N}|\xi_n|^2\varphi(n)/P(n)^2\ll Y^{o(1)}N^2/L^2$
in the bound for $\mathcal S^2$. The second is the expanded
square with $q_1 p\equiv q_2\ell\bmod n$,
$m n\equiv a\bmod q_1$, $m_2 n\equiv a\bmod q_2$, and weights
$\gamma_{q_1}\ov{\gamma_{q_2}}F(m)\ov{F(m_2)}$.
For fixed $q_i,n$ each $m$ variable has $O(U_0)$ choices.
For fixed $q_i,m$ the number of possible $n$ is $O(1+N/Q)=Y^{o(1)}$.

When $q_1p=q_2\ell$ the second factor costs at most
$Y^{o(1)}NQLU_0^2$ by the divisor bound. Otherwise $n$ divides a
nonzero integer, and $p=\ell$ or $(q_1q_2,p\ell)>1$ costs
$Y^{o(1)}Q^2LU_0^2$. Discard also $g=(q_1,q_2)>H$ at cost
$Y^{o(1)}Q^2L^2U_0^2/H$ by summing $g^{-2}$. In the rest write
\[
 q_1=gs,\quad q_2=gt,\quad (s,t)=1,\quad
 sp-t\ell=rn,\qquad 0<|r|\ll LST/g.
\]
Since $(sp,t\ell)=1$, we have $(rn,stp\ell)=1$.
Keep only
\begin{equation}\label{retained}
                 |r|\ge LST/H,\qquad (m,r)\le H.
\end{equation}
Given $g,s,m,\ell$, take the $Y^{o(1)}$ possible $n$ and count
the rejected nonzero $r$. There are $O(Y^{o(1)} LST/H)$, by
counting small values and multiples of divisors of $m$ larger than
$H$. The class $sp\equiv rn\bmod\ell$ leaves $O(1)$ choices of $p$,
and $t$ follows. Thus the loss is
$\ll Y^{o(1)}QML^2 ST U_0/H$.
Multiplying by the first factor and dividing by $Y^4$, these
discards contribute $O(Y^{o(1)}E^2/H)$, since
$(T/S)^2 U_0^2\ll E^2$ and $T^2 U_0\ll E^2$.
Denoting the remaining second factor by $\mathcal W$, we have
\begin{equation}\label{first}
 \frac{\mathcal S^2}{Y^4}\ll Y^{o(1)}
      \left(\frac{E^2}{H}+
              \frac{|\mathcal W|}{Y^2L^2S^2}\right).
\end{equation}

\subsubsection*{Second square and the minor}
Take the unique $su-tv=a$, $1\le u\le t$.
As in \cite[(17)--(18)]{L}, the congruences give
\begin{equation}\label{recover1}
 \ell m=js+rv,\qquad p m_2=kt+ru,\qquad
 |j|,|k|\ll Lg(S/T+ST)\ll Y^{o(1)} Lg E^2 .
\end{equation}
Indeed reduce $rn=sp-t\ell$ modulo $s$ and $t$ and cancel $n$.
The full lift back to the original moduli is equivalent to
\begin{equation}\label{recover2}
 g\ell\mid vp-u\ell+jn,\qquad gp\mid vp-u\ell+kn.
\end{equation}
Indeed direct substitution gives
\[
 s(vp-u\ell+jn)=\ell(mn-a),\qquad
 t(vp-u\ell+kn)=p(m_2n-a).
\]
These equalities also prove the converse without requiring $(g,st)=1$.
Keep $(g,s,t,\ell)$ outside Cauchy--Schwarz. With
$z=(p,r,j,k)$ and $B_z=F(m)\ov{F(m_2)}$ when all conditions hold
and zero otherwise, we obtain
\[
 |\mathcal W|^2\ll Q^2L\,\mathcal V,\qquad
       \mathcal V=\sum_{g,s,t,\ell}\abs{\sum_z B_z}^2.
\]
For fixed outer variables and $p$, $n$ divides $sp-t\ell\ne0$.
There are at most $Y^{o(1)}Q^2 L^2 U_0^2$ single terms and
$Y^{o(1)}Q^2L^3 U_0^4$ terms in the square.

With primes on variables denoting the second copy, set
\begin{align}
 d&=\frac{jr'-j'r}{\ell}=\frac{r'm-rm'}s,\quad
 b=jt+ru,\quad b'=j't+r'u, \label{minor}\\
 X_0&=(m,m')^{\mathsf T},\qquad B=(b,b')^{\mathsf T}.\nonumber
\end{align}
The denominators $\ell$ and $s$ in \eqref{minor} are coprime, so $d$ is integral.
Using $|r|,|r'|\ll LST/g$ gives $|d|\ll LS^2$. Retain only
\begin{equation}\label{mincut}
             |d|>LS^2/D_*,\qquad rk'-r'k\ne0 ,
\end{equation}
and write $\mathcal V_*$ for this part.
For fixed outer variables and $z$, each $d$ determines $r'$ in
a class modulo $|r|/(m,r)\ge LST/H^2$. This leaves $O(H^2)$ choices,
then fixes $m'$, gives $Y^{o(1)}$ choices of $n'$ and determines
$p'$. There are $O(U_0)$ choices of $m'_2$. The rejected minors
thus cost $Y^{o(1)}Q^2L^3 S^2 H^2 U_0^3/D_*$. For the second exclusion
$r p'm'_2=r' p m_2$ forces $p'\mid p m_2$, giving $Y^{o(1)}$ choices
of $p',n'$ and $O(U_0^2)$ choices for both new $m$ variables.
Divide by the scale $V_0=Y^2L^3 S^4/T^2$. Since
$T^4 U_0^3/S^2\ll E^4$ and $(T/S)^4 U_0^4\ll E^4$,
\begin{equation}\label{second}
 \frac{|\mathcal V-\mathcal V_*|}{V_0}
   \ll Y^{o(1)}\left(\frac{E^4H^2}{D_*}+\frac{E^4}{L}\right).
\end{equation}

\subsubsection*{Third square}
We have $\det(X_0,B)=ad$ and $sb=t\ell m+ar$ with the analogous
formula for $b'$, whence $b,b'\asymp LM$. For fixed $X_0$
with $h=(m,m')$, $h\mid ad$ gives $O_a(LS^2/h)$ nonzero minors,
and the possible $B$ for one minor are spaced by $X_0/h$.
Thus there are $O_a(Y^2L^2S^4)$ matrices. Each matrix determines $d$.
Given $\pi=(g,\ell,z,z')$ we recover
\begin{equation}\label{recover3}
 s=\frac{r'm-rm'}d,\quad v=\frac{jm'-j'm}d,\quad
 t=\frac{r'b-rb'}{\ell d},\quad u=\frac{jb'-j'b}{\ell d}.
\end{equation}
The remaining two arguments are
\[
 L_{\pi,1}(B)=\frac{b+(k-j)t}{p},\qquad
 L_{\pi,2}(B)=\frac{b'+(k'-j')t}{p'}.
\]
Their numerator rows after clearing denominators $p\ell d,p'\ell d$
are $(kr'-rj',r(j-k))$ and $((k'-j')r',jr'-k'r)$, whose determinant
is $\ell d(kr'-k'r)\ne0$. Call $\pi$ admissible if the recoveries
give a retained term. Cauchy--Schwarz to remove $F(m)\ov{F(m')}$
now gives
\[
 |\mathcal V_*|^2\ll Y^2 L^2 S^4\,\mathcal U,\qquad
 \mathcal U=\sum_{X_0,B}
   \abs{\sum_{\pi\ {\rm admissible}}
           \ov{F(L_{\pi,1}(B))}\,F(L_{\pi,2}(B))}^2 .
\]

\subsubsection*{Repeated directions}
We give the refined count, including the free variable in
\cite[Lemma 4.3]{L}. At fixed $(X_0,B)$ and a fixed primitive
direction $(A,C)$, suppose $(kr'-rj',r(j-k))=h_0(A,C)$.
If a term exists then $A,C$ have polynomial size in $Y$.
The equality $p\ell d m_2=h_0(Ab+Cb')\ne0$ shows that $p$ divides
the fixed integer $Ab+Cb'$ or $h_0$. In the second case
$p\mid j-k$ since $(p,r)=1$, and $p\mid b$.
Thus $p$ has $Y^{o(1)}$ choices.
The identity $s(pm-b)=r(mn-a)$ with $(r,s)=1$ gives
$r\mid pm-b\ne0$, also allowing $Y^{o(1)}$ choices.

By \eqref{recover3}, $r'm\equiv rm'$ and $r'b\equiv rb'$
modulo $|d|$. Hence $r'$ lies in at most one class modulo
$|d|/(m,b,d)$, and $(m,b)\le |a|(m,r)\ll_a H$.
By \eqref{mincut} this leaves $O(1+D_*HT/S)$ choices.
The prime $\ell$ divides $r'b-rb'=\ell d t\ne0$.
Since $r'\mid p'm'-b'$ and $|r'|/(m',r')\ge LST/H^2$,
there are $O(1+H^2/(ST))$ choices of $p'$.
Together the two parenthesized counts are $O(D_*H^3)$, since
$D_*HT/S$ and $H^2/(ST)$ both tend to infinity and $S\gg1$.

There are at most $H$ choices of $g$. We now know $s,t$ and
hence $u,v,j,j'$. The direction fixes $k$ by
$k(Cr'+Ar)=r(Aj+Cj')$, whose left coefficient cannot vanish
since the two rows $(r,r'),(j,j')$ are independent.
For $k'$ use \eqref{recover2}. As $(n',gp')=1$ the residue
of $k'$ modulo $gp'$ is determined. Also $p'm'_2=k't+r'u$
restricts $k'$ to an interval of length $O(p'M/t)$.
Thus it costs $O(1+M/Q)=O(U_0)$ choices.
Interchanging copies covers the second direction as well.
The multiplicity is at most $Y^{o(1)}D_*H^4 U_0$.
The terms of $\mathcal U$ having a repeated direction therefore cost
\begin{equation}\label{repeatbound}
 \ll Y^{o(1)} Q^2 L^3 U_0^5 D_*H^4
 \ll \frac{Y^{2+o(1)}L^4 S^4}{T^4}\,
            \frac{E^6 D_* H^4}{L},
\end{equation}
since $T^6 U_0^5/S^4\ll E^6$.

\subsubsection*{Four distinct directions}
Fix $d,\pi,\widetilde\pi$ in the remaining terms. We record explicitly
the size and congruence checks in the change of coordinates of
\cite[Section 4.6]{L}. Each prime is at most $2L$,
$|r|,|r'|\ll LE^2$, $|d|\ll LE^2$, and
$|j|,|k|,|j'|,|k'|\ll Y^{o(1)} LHE^2$.
The number of triples is at most $L^{22}$, since
\[
 1+2/24+2\left(0.09+3+2(1+2/24)+4(1+0.09+2/24)\right)<22 .
\]
At $\det(B,X_0)=-ad$, the recoveries give $su-tv=a$.
Enforce $(gst,a)=1$ so $(s,t)=1$. Integrality in
\eqref{recover3} uses denominator $\ell d$, and integrality of
$n=(sp-t\ell)/r$ adds a factor $|r|$. The conditions
\eqref{recover2} then add $g\ell$ and $gp$ by divisibility.
The same checks apply to the primed variables. Integrality of
$m_2,m'_2$ uses $p\ell d,p'\ell d$. The gcd conditions of
\eqref{retained} are on $m,m'$ themselves, and the other required
coprimalities follow from the lifted congruences or involve only
fixed small integers. For example $(n,gst)=1$ follows from
$mn\equiv a\bmod gs$, $m_2 n\equiv a\bmod gt$ and $(a,gst)=1$.
The condition $(rn,stp\ell)=1$ follows from $(sp,t\ell)=1$.
Thus each common modulus can be taken to divide
$|a g\ell^2 drr'pp'|$, of size $O_a(L^{7+0.09+6/24})$.
In particular, writing $s=S_1/d$, $t=T_1/(\ell d)$ with
integral linear numerators gives $n=(pS_1-T_1)/(dr)$.
The two conditions in \eqref{recover2} can therefore be tested
modulo $|g\ell^2dr|$ and $|gp\ell dr|$, respectively.
All these tests remain valid when the divisors share primes.
The product for the two choices is at most $L^{16}$.

The size restrictions, including $1\le u\le t$, are a bounded
number of linear inequalities. After clearing denominators their
coefficient heights, and those of the four forms, are below $L^4$
by \eqref{recover1}--\eqref{recover3}. Indeed the numerator rows
of the recoveries at common denominator $\ell d$ have entries
$O(Y^{o(1)}L^2 HE^2)$ and the recovery of $n,n'$ costs at most
another $O(L)$. We may impose explicitly the redundant bounds
$b,b'\asymp LM$, $m,m'\sim M$ with absolute constants, for instance
$LM/3\le b,b'\le 9LM$ for large $Y$.
The factors $\gamma_q$ and $\xi_n$ have already been
removed by the first two squares.

Apply Proposition~\ref{columnprop} with $v=B$, $w=X_0$,
$H_1=L^{16}=Y^{8\cdot10^{-6}}$, $V_1=LM/3$, $W_1=3M$,
$D=-ad$ and $U=L^{24}$. The four functions are $F$ or its
conjugate. Thus the exponent in the hypothesis of that proposition
can be taken to be $2c$ in the present notation. For every content $h\mid |ad|$ we have
$h\ll_a LE^2$, $p_0\asymp M$ and
\[
 \frac{hW_1}{V_1}(p_0+V_1/h)^2
 \ll M^2(h/L+1+L/h)\ll M^2 L .
\]
As $Y^{-2c}=L^{-64}$, the whole contribution from distinct
directions is at most
\begin{align*}
 &Y^{2-2\cdot10^{-5}}L^{22}
   +Y^{o(1)} L^{22} M^2 L
        \left(L^{-24}+L^{16+24-64}\right)
       \ll Y^2 L^{-1/2}.
\end{align*}
This is smaller than the allowed bound in \eqref{repeatbound}.

\subsubsection*{Power check}
The ratios in \eqref{first}, \eqref{second} and \eqref{repeatbound}
satisfy
\[
 \frac{E^2}H=L^{-1/150},\qquad
 \frac{E^4H^2}{D_*}=L^{-1/75},\qquad
 \frac{E^6 D_* H^4}{L}=L^{-0.03}.
\]
Consequently $\mathcal V/V_0\ll Y^{o(1)}L^{-1/75}$
and $|\mathcal W|/(Y^2L^2 S^2)\ll Y^{o(1)}L^{-1/150}$.
Taking the square root in \eqref{first} gives the claimed
$L^{-1/1000}$ with room.
\end{proof}

\section{The central convolution in arithmetic progressions}\label{central}
For this step the modulus is already near $Y$, and only a single
fixed residue is needed. Let $M=U V$, $\min(U,V)\ge M^{0.3}$ and
assume \eqref{lengths}. Let $\alpha_u,\beta_v,\xi_n$ be supported
on $u\sim U,v\sim V,n\sim N$, respectively, bounded by fixed powers
of the divisor function. Write $C=\alpha*\beta$ for Dirichlet
convolution. Assume that $\xi$ satisfies the Siegel--Walfisz
condition of \cite[(4)]{L}, namely for $(a',k)=1$, $j,k\ge1$,
every interval $I\subset (N,2N]$ and every $A>0$,
\begin{equation}\label{sw}
 \sum_{\substack{n\in I\\n\equiv a'\bmod k\\(n,j)=1}}\xi_n
 -\frac1{\varphi(k)}\sum_{\substack{n\in I\\(n,jk)=1}}\xi_n
 \ll_A N\tau(j)^{B_1}(\log N)^{-A}
\end{equation}
for a fixed $B_1$. Here $\tau$ is the divisor function.
\begin{prop}[The central convolution]\label{centralprop}
With $a$ fixed, under \eqref{lengths} and the hypotheses just
stated, one has
\begin{equation}\label{centralbound}
 \sum_{\substack{q\sim Q\\(q,a)=1}}\left|
 \sum_{m,n} C(m)\xi_n
 \left(\ind_{mn\equiv a\bmod q}-\frac{\ind_{(mn,q)=1}}{\varphi(q)}\right)
 \right|\ll_{a,A} Y^2(\log Y)^{-A}
\end{equation}
for every $A>0$. The constants can also depend on the fixed bounds
on the coefficients and in \eqref{lengths}, \eqref{sw}.
\end{prop}
\begin{proof}
First, in \eqref{centralbound} discard every modulus $q$ whose
powerful part $f$ exceeds $Y^{0.0001}$. Here $f$ is the product of
the exact prime powers of exponent at least two in $q$.
Every powerful integer is of the form $b^2c^3$, whence
$\sum_{f>Z,\ f\ \mathrm{powerful}}1/f\ll Z^{-1/2}$ by summing in
$b$ first. There are $O(QY^{-0.00005})$ discarded moduli.
In the original sum, before splitting $C$, each costs
$O(Y^{2+o(1)}/Q)$ by counting products $mn\asymp Y^2$ in the
progression and bounding the multiplicity by the divisor bound.
Their total is negligible. All modulus sums in this section below
are restricted to the remaining moduli.

\subsubsection*{The remainder and the conductor projections}
Put $R=M^{0.01}$, $T_0=R^{3/2}$, $W=R^{1/10}$. For $(a,q)=1$ use
\[
 P_Z(l)=\frac1{\varphi(q)}
   \sum_{\substack{\chi\bmod q\\\operatorname{cond}(\chi)\le Z}}
              \ov{\chi(a)}\chi(l),\qquad D_q(l)=\ind_{l\equiv a\bmod q}.
\]
Take the model with $X=M$ and a prime $4000M<p_0<8000M$.
In the next identity $G$ and $F=C-G$ are restricted to $(M,4M]$.
Use the decomposition, with the coefficient evaluated at $m$
and the projection at $mn$,
\[
 C(D_q-P_1)=F(D_q-P_W)+G(D_q-P_R)
                +G(P_R-P_W)+C(P_W-P_1).
\]
By Proposition~\ref{normbound} the two dyadic restrictions of
$F$ have $U^3$ norm $\ll M^{-1.65\cdot10^{-5}}\log M\le Y^{-c}$
for large $Y$. Apply Proposition~\ref{raw} to both, normalizing
the coefficients by $Y^{o(1)}$ where needed. Replacing the length
$M$ by $2M$ in the second dyad is allowed by \eqref{lengths}
and the range for $p_0$. This deals with $F D_q$.

For $F P_W$, a character of conductor $d$ mod $q$ is a
combination of at most $d\tau(q)$ residue indicators with coefficients
of modulus at most one, by detecting coprimality and expanding
the inducing character. Each indicator costs one in additive Fourier
$\ell^1$. By \eqref{modelprops}, also valid after a logarithmic
loss for interval cuts, the sum against $F$ is at most
$Y^{o(1)}dM R^{-1/2}$. There are at most $W\tau(q)$ characters
in the projection. The total cost is
$Y^{o(1)}MN W^2 R^{-1/2}$, which saves a power.

For $G(P_R-P_W)$ and for $C(P_W-P_1)$ with conductor above
$(\log Y)^B$, use the multiplicative large sieve in the form
\cite[Lemma 9.1]{L}. On a conductor dyad of size $D$ the bound is
\[
 \Theta\log Y\left(\frac{MN}{D}+\sqrt{MN}D+
                      M\sqrt N+N\sqrt M\right),
\]
with $\Theta=Y^{o(1)}$ for $G$, and $\Theta=(\log Y)^{O(1)}$
for $C$ by divisor moments.
To see this bound, let $f_1,f_2$ be the two sequences and
$\|f_1\|_2^2\le\Theta M$, $\|f_2\|_2^2\le\Theta N$ with counting
measure. Write $q=dj$ for a conductor $d\sim D$. For fixed $j$
absorb $(n,j)=1$ and $(m,j)=1$ into the coefficients, and extend
the absolute sum over all primitive characters of conductor $d$.
Using $\varphi(dj)\ge\varphi(d)\varphi(j)$, Cauchy--Schwarz and
the multiplicative large sieve give at most
\[
 \frac{\Theta\sqrt{MN}}{D\varphi(j)}
             O\left(\sqrt{(D^2+M)(D^2+N)}\right).
\]
Sum over $j\le Y^2$ using $\sum 1/\varphi(j)\ll\log Y$.

In the first case $D\gg W$, and
in the second choose $B$ sufficiently large. For the remaining
nonprincipal characters, write $q=dj$ and use \eqref{sw} with
$k=d$. The principal term cancels against the inducing primitive
character, giving a bound $O_{A'}(dN\tau(j)^{B_1}(\log N)^{-A'})$
for its sum against $\xi$. Sum over $m$, over at most $d$ characters
per $d,j$, and with weight $1/\varphi(dj)$. The costs beyond $MN$
are powers of logarithms since $d\le(\log Y)^B$ and
$\sum_{j\le Y^2}\tau(j)^{B_1}/j\ll(\log Y)^{O(1)}$.
This suffices by taking $A'$ large.

\subsubsection*{The rational phases}
For $G(D_q-P_R)$ we give the margins required by the choice of $R$.
As in \cite[Section 9.3]{L}, expand the Ramanujan sums and sum
by parts in $m$. There are at most $R^2$ phases, the smooth weight
has supremum and total variation $O(T_0)$ by scaling the Schwartz
kernel, and $\sum_y |C(y)|/y\ll Y^{o(1)}$. It suffices to bound
\[
 \sum_{\substack{q\sim Q\\(q,a)=1}}
 \abs{\sum_n\xi_n\sum_{m\in I} e(hm/k)
     (D_q(mn)-P_R(mn))}
 \ll Y^{1.964}
\]
for each reduced fraction $h/k$, $1\le k\le R$, and interval
$I\subset(M,4M]$ common to the moduli. Indeed
$R^2T_0=M^{0.035}\le Y^{0.0351}$.

Both terms vanish unless $(n,q)=1$. Their means in $m$ over a
common period are both zero for $k\nmid q$ and equal to
$q^{-1}e(ha\ov n/k)$ for $k\mid q$.
In the first case the lifts of each residue modulo $q$ cancel.
In the second case the additive character
on units is a combination of characters induced from modulus $k$.
All these characters have conductor at most $k\le R$, so that
the projection preserves the complete average.
In the $P_R$ term, after M\"obius inversion for coprimality, the
period on multiples of each divisor of $q$ is at most $R^2$.
Replacing this term by its mean times the number of integers in $I$
therefore costs $O(R^3\tau(q)^2/\varphi(q))$ per $n,q$, admissible
since $Y^{o(1)}NR^3\ll Y^{1.04}$.

Write $q=zq'$ with $z$ its part supported on the primes of $k$.
Since $z$ divides $f\,\operatorname{rad}(k)$, we have
$z\le kY^{0.0001}$. For fixed $k$ the number of possible $z$ is
$Y^{o(1)}$. Indeed for every fixed $\epsilon>0$,
$\sum_{z\mid k^\infty}z^{-\epsilon}=\prod_{l\mid k,\ l\ {\rm prime}}
(1-l^{-\epsilon})^{-1}\le Y^{o(1)}$, and we can take $\epsilon$
arbitrarily small in the counting bound.

Expand $D_q$ by additive characters. Take the representative of
$i\bmod q$ with $-kq/2<l=ki-hq\le kq/2$. The zero term is
precisely the mean. The other terms are
\[
 e(i a\ov n/q)\,\frac1q\sum_{m\in I} e(-lm/(kq)),
\]
with the second factor $O(k/|l|)$.
Linearize the absolute values over $q$. Fix $z,l$ and a unit
class of $n\bmod z$. The part of the phase modulo $z$ now depends
only on $q$, and the part modulo $q'$ is
$e_{q'}(a l\,\ov{zkn})$. There is an additional sparsity condition.
Writing $g=(k,z)$, we must have
\begin{equation}\label{sparse}
                  g\mid l,\qquad hz q'\equiv-l\bmod k .
\end{equation}
Since $(h,k)=1$, this confines $q'$ to one residue class modulo
$k/g$. In particular the numbers of available $n,q'$ are
$O(N/z)$ and $O(Qg/(zk))$, respectively.
Here $N/z$ and $Qg/(zk)$ tend to infinity by \eqref{lengths}
and $z\le kY^{0.0001}$.

Apply the trilinear bound of Bettin and Chandee
\cite[Theorem 1]{BC} with the third variable fixed at one and
the two sequences on $zkn$ and $q'$. Their ambient dyadic lengths
are $O(zkN)$ and $O(Q/z)$, whose product is $O(kNQ)$
and dominates $|al|$. Indeed $|l|\ll kQ$ and $a$ is fixed.
The coprimality condition in that theorem is $(zkn,q')=1$.
It is equivalent here to $(n,q')=1$, since $(zk,q')=1$.
For fixed $z,l$ and the class of $n$ modulo $z$, the other
restrictions and the coefficient of the geometric sum depend on
$q'$ alone. The support counts bound the product of
coefficient norms by
\[
 Y^{o(1)} \frac{k}{|l|}\sqrt{\frac{g}{k}}\frac{\sqrt{NQ}}z .
\]
In the present range
\[
 k\le Y^{0.01001},\qquad \max(zkN,Q/z)\ll Y^{1.0202},\qquad
 kNQ\ll Y^{2.0101}.
\]
After extracting the factor $Y^{o(1)}(k/|l|)\sqrt{g/k}/z$
we obtain the upper bound
\[
 Y^{1+\lambda/24}
  \left(Y^{2.0101\cdot7/20+1.0202/4}
         +Y^{2.0101\cdot3/8+1.0202/8}\right)
 \ll Y^{1.9587}.
\]
The $z$ possible classes of $n$ cancel the denominator $z$.
Sum over $0<|l|\ll kQ$ with $g\mid l$, gaining the factor
$1/g$ in the harmonic sum. Thus the cost for fixed $z$ is
$\ll Y^{1.9587+o(1)}\sqrt{k/g}$. Summing over $z$ gives
$O(Y^{1.964})$, since $1.9587+0.01001/2<1.964$.
This proves the phase bound. In particular the total contribution
of $G(D_q-P_R)$ is $\ll Y^{1.964+0.0351+o(1)}=Y^{1.9991+o(1)}$.
Together with the preceding estimates this proves \eqref{centralbound}.
\end{proof}

\section[Proof of Theorem 1.1]{Proof of Theorem~\ref{main}}\label{primes}
We spell out how the length assumptions replace the ones in
\cite[Sections 10--12]{L}. Take
\[
 \eta=10^{-8},\qquad \theta=1.01\cdot10^{-8},\qquad
 \delta=1.02\cdot10^{-8},\qquad
 \eta<\theta<\delta<\lambda/48=1/(96\,000\,000).
\]
More generally, for any fixed $0<\eta<1/96{,}000{,}000$,
choose $\theta,\delta$ strictly between $\eta$ and $\lambda/48$
in the indicated order. The inequalities below have the same
margins except for the positive gaps between these parameters.
For $x<y\le2x$ put $Y=\sqrt x$. Work with
$\tfrac12Y(\log x)^{-B_0}\le Q\le x^{1/2+\theta}$.
An error is negligible here if its sum of absolute values over
$q\sim Q$, $(q,a)=1$, is $O_{a,A,B_0}(x(\log x)^{-A})$ for
each $A$, uniformly in $y$.

\subsection{Rough factors and the unbalanced input}
We follow the prime decomposition of
\cite[Sections 8--10]{B} and \cite[Sections 10--12]{L}.
Let $z=x^{0.16}$, $z_0=\exp(\log x/(\log\log x)^3)$ and
$H_0(n)=\ind_{n>1,\ P^-(n)>z}$, where $P^-$ denotes the least
prime factor and $P^-(1)=\infty$. The convolution logarithm
$\sum_{j=1}^6(-1)^{j-1}H_0^{*j}/j$ agrees with the prime
indicator on $(x,2x]$ except at prime powers. This follows from
the Euler product for $\ind_{\{1\}}+H_0$ and $z^7>2x$.
A product $w\asymp x$ costs at most
$\tau(|w-a|)+O(\log x)$ in total absolute discrepancy, so
higher powers have negligible cost.

Subdivide the factors into dyadic intervals and then boxes of
relative widths $(\log x)^{-B}$, with $B$ large depending on
the required saving. The number of boxes is a power of $\log x$.
Conditions on monomials, including ordering and total product,
can be imposed by discarding boundary boxes. Indeed at fixed other
variables a boundary restricts one coordinate to relative length
$O((\log x)^{-B})$, and all scales are at least $x^{0.16}$.
Thus only $O(x(\log x)^{-B+O(1)})$ tuples are affected, by summing
reciprocals of the remaining factors. For any $T_*$ deleted tuples
of products $w\asymp x$, with multiplicities bounded by $\tau(w)^C$
for fixed $C$, the total loss is at most
\[
                       \sqrt{x T_*}(\log x)^{O_C(1)} .
\]
This follows by Cauchy--Schwarz on tuples and then on integers
using fixed moments of $\tau(w)$ and $\tau(|w-a|)$.
Hence the boundary loss is negligible, and larger logarithmic
savings can absorb the number of retained boxes.

The product of any nonempty group of coordinates gives bounded
coefficients satisfying \eqref{sw}. Indeed the number of prime
factors is bounded. Write one coordinate as $p v$, where $p>z$
is its least prime factor. With $v$ and the other coordinates
fixed, $p$ runs through the primes in an interval, including the
condition $p\le P^-(v)$. If the product $w'$ of the remaining
parts has a common prime with $jk$ in \eqref{sw}, both counts
vanish. Otherwise for $k$ at most a fixed power of $\log N$ apply
Siegel--Walfisz on this prime interval, omitting at most $\tau(j)$
primes dividing $j$. All nonempty prime intervals have upper
endpoint at least $z$. There are $O(N/z)$ choices of $w'$ with
bounded multiplicities and $\sum 1/w'\ll\log N$. For larger $k$
use bounded multiplicity and $1/\varphi(k)\ll k^{-1/2}$, choosing
the logarithmic cutoff large enough.

\subsubsection*{Lowering a sifting threshold}
Within retained boxes we may replace any selected $H_0$ by
$\ind_{P^-(n)\ge z_0}$ at negligible cost. Make the changes one
at a time. For each difference write the coordinate as $p v$ with
$z_0\le p\le z$ prime and $p\le P^-(v)$. Divide $p$ into dyads
$p\sim N_1$ and then intervals of relative width $(\log x)^{-B'}$.
For fixed remaining variables, including $v$, ambiguous intervals
for $p\le P^-(v)$ or the coordinate endpoints cost
$O(N_1(\log x)^{-B'}+1)$ integers in the dyad.
The remaining tuples number $O((x/N_1)(\log x)^{O(1)})$,
so the preceding deletion estimate applies with $B'$ sufficiently
large. This also covers earlier replacements, since multiplicities
are still divisor bounded.

The retained sum now has as its short sequence the primes in a
subinterval of $(N_1,2N_1]$, satisfying the Siegel--Walfisz
condition at scale $N_1$. The long sequence groups all other
parts and is bounded by a fixed higher divisor function.
Apply Fouvry--Radziwi\l\l\ \cite[Corollary 1.1(iii)]{FR} on each
dyadic modulus range. The product is already in $(x,2x]$,
so inserting that restriction changes nothing. On nonempty
dyads of lengths $M_1,N_1$ we have $M_1N_1/2\le x\le4M_1N_1$.
The size tests with $\epsilon=10^{-4}$ hold since
\[
 \exp((\log x)^\epsilon)\le z_0/2\le N_1\le x^{0.16},
 \quad 0.16<101/630-\epsilon,\qquad
 0.5+\theta<53/105-\epsilon.
\]
Also $1\le |a|\le(x/4)^{\epsilon/1000}$ for large $x$.

\subsection{At most three intervals}
The argument for three intervals follows \cite[Section 9]{B} and
\cite[Section 11]{L}, using the treatment of composite moduli
in \cite{I3} and the correlations of \cite[Section 20]{M}.
For one or two coordinates, and for three whose maximum scale is
$\ll x^{0.41}$, lower all thresholds. Expand
$\ind_{P^-(n)\ge z_0}$ by inclusion-exclusion, retaining only
square-free divisors $d_i\le x^{10^{-6}}$ with primes below $z_0$.
The reciprocal sum of the omitted divisors in one coordinate is
\[
 \le e^{-10^{-6}(\log\log x)^3}
       \prod_{p<z_0}(1+p^{-1+1/\log z_0})
 \ll e^{-10^{-6}(\log\log x)^3}(\log x)^{O(1)} .
\]
Counting multiples and using the deletion estimate with divisor
multiplicities handles the discarded terms. In the retained sum
we may suppose $(q,\prod_i d_i)=1$, as otherwise both terms vanish.
Divide the intervals by $d_i$ and use the class
$b=a\ov{\prod_i d_i}\bmod q$.

One interval costs $O(1+\tau(q)/\varphi(q))$ by counting and
M\"obius inversion. For $j=2,3$, let $T_i$ be the divided scales
and let $G_i(h)$ be the sum of $e_q(-hn)$ over the $i$-th interval.
Use the complete sum
\[
 F_q(\mathbf h;b)=
 \sum_{b_1\cdots b_j\equiv b\bmod q} e_q(\mathbf h\cdot\mathbf b),
\]
over residue tuples. Fourier inversion gives the discrepancy as
\begin{equation}\label{completeinterval}
 \frac1{q^j}\sum_{\mathbf h\bmod q}\prod_i G_i(h_i)
 \left(F_q(\mathbf h;b)-\frac{\prod_i\mathfrak c_q(h_i)}{\varphi(q)}\right).
\end{equation}
If any $h_i=0$ the bracket vanishes by summing the other units
freely. For centred nonzero $h$ we have
$|G_i(h)|\ll\min(T_i,q/|h|)$, $|\mathfrak c_q(h)|\le(h,q)$.
The Ramanujan term therefore costs $q^{-1+o(1)}$.
For $j=2$, the Weil bound for Kloosterman sums \cite[Corollary 11.12]{IK} gives
$|F_q|\le\tau(q)q^{1/2}(h_1,h_2,q)^{1/2}$, so the total is
$O(q^{1/2+o(1)})$ by summing over common divisors. Both results
save a power after summing over moduli and the $d_i$.

For $j=3$, omit moduli with powerful part $f>x^{0.001}$ before
divisor expansion, as in Section~\ref{central}. Write $q=fr$ and
order the divided scales $T_1\le T_2\le T_3$, so
$T_3\ll x^{0.41}$ and $T_1 T_2\ll x^{2/3}$. Fix signs and dyadic
ranges $|h_i|\sim H_i$ starting at $H_i=1/2$. Set
$B_i=\min(T_i,q/H_i)$ and $\zeta_i=H_i B_i/q$.
For the square-free $r$, specify at each prime which frequencies
vanish there, giving $x^{o(1)}$ patterns. Let $D$ be the product
of primes at which at least one vanishes, $g$ that of primes at
which all vanish, and $d'_i=(r,h_i)$. At a prime $p\mid D$,
one, two or three zeros give local factors $1,-(p-1),(p-1)^2$
respectively. At $m=r/D$ the remaining factor is
\[
 m\,{\rm Kl}_3(b\,\ov{(fD)^3}h_1 h_2 h_3;m),\qquad
 {\rm Kl}_3(t;m)=m^{-1} F_m((1,1,1);t),
\]
by CRT. Use $|F_f|\le f^2$ and $|{\rm Kl}_3(t;m)|\le3^{\omega(m)}$
for units by Deligne and CRT, as in \cite[Lemma 20.1]{M}.
Thus $|F_q|\le x^{o(1)}qfg$. The count of multiples of $d'_i$
and $g/\prod d'_i\le1/D$ give a bound
$x^{o(1)}qf D^{-1}\prod_i\zeta_i$, sufficient for $D>x^{0.01}$.

Otherwise $m\ge x^{0.488}$ for large $x$. Fix $h_3\bmod f$,
leaving the $f$-factor dependent only on $h_1,h_2$. Group
$l=|h_1 h_2|$, $k=|h_3|$, and write $J=H_1 H_2$, $Z=H_3$.
After the preceding normalizations the sum to estimate has the form
\[
 \left|\sum_{\substack{J<l\le4J,\, k\sim Z\\(lk,m)=1}}
       A_l C_k {\rm Kl}_3(tlk;m)\right|
 \ll x^{o(1)}JZ\left(Z^{-1/2}+m^{1/4}J^{-1/2}+m^{-1/4}\right)
\]
with $(t,m)=1$, $|A_l|\ll\tau(l)$, $|C_k|\ll1$.
For $J<2$ use the pointwise bound. Otherwise apply Cauchy--Schwarz
in $l$ and majorize the $l$-range after squaring by smooth
nonnegative cutoffs at $J,2J$. The diagonal uses the pointwise
bound. For $k\ne k'$ use \cite[Lemma 20.2]{M} with $s=m$ and
$r_1=r_2=1$ to bound the correlation by
$x^{o(1)}(1+J/m)\sqrt{m(k-k',m)}$.
The gcd square roots sum to $O(x^{o(1)}Z^2)$ by counting nonzero
differences divisible by each divisor of $m$. This gives the
displayed estimate on taking square roots.

Sum over at most $f$ classes. Using
$\zeta_i/\sqrt{H_i}\le\sqrt{T_i/q}$ and $m\le q$, the resulting
contribution to \eqref{completeinterval} is bounded by
\[
 x^{o(1)} q f^2 g
 \left(\sqrt{T_3/q}+\sqrt{T_1T_2}/q^{3/4}+m^{-1/4}\right)
       \ll q x^{-0.028},
\]
since $f^2g\le x^{0.012}$ and $q\ge x^{1/2-o(1)}$.
Together the ranges cost $O(q x^{-0.008})$ per divided box.
The total $O(Q^2 x^{3\cdot10^{-6}-0.008})$ is negligible.

\subsection{Noncentral partitions}
For a group of three blocks of scales $K,L',M'$ let
$k,l,m'$ denote their base-$x$ logarithms, $s'=k+l$ and
$\vartheta=\log_x Q$. Here $KL'M'\asymp x$ and each block
is nonempty. We apply the following tests only for
$s'>0.5+\delta$, so $s'-\vartheta\ge\delta-\theta$ up to
$O(1/\log x)$ from dyadic scales. Take a fixed
$0<\epsilon<(\delta-\theta)/100$.
\begin{enumerate}
\item[(i)] For $s'\le 0.565$ put the larger block first.
We have $L'\le K\le(KL')^{3/4}$ after ordering the actual
scales, because $l\ge0.16+O(1/\log x)>s'/4$.
Also $0.565<4/7-\epsilon$ and
$1/2-\epsilon/2<\vartheta<127/224-10\epsilon$ for large $x$.
Apply \cite[Lemma 8.6]{M}.
\item[(ii)] When $L'$ is a single coordinate, lower its sifting
threshold. If $3k-l+\vartheta<0.99$ and $k-l+2\vartheta<0.99$,
the bounds $K^3Q<L'x^{1-\epsilon}$ and $KQ^2<L'x^{1-\epsilon}$
hold. Apply \cite[Lemma 8.5]{M} to this interval.
\item[(iii)] When $k+\vartheta<0.97$, $s'+\vartheta/7<0.68$
and $s'+3l+\vartheta<1.77$, apply \cite[Proposition 8.3]{M}.
Indeed $0.68<153/224-10\epsilon$ and $1.77<57/32-10\epsilon$.
The upper bound $Q<x^{7/10-\epsilon}$ is clear and the
logarithmic lower bound follows by taking the saving exponent
in that proposition larger than $B_0+2$.
\end{enumerate}
In (i) and (iii) both designated blocks have all prime factors
larger than $z_0$ and the first satisfies \eqref{sw}.
In each case the discrepancy is negligible.

Write $t_1\ge\cdots\ge t_j$ for the base-$x$ logarithms of the
coordinates. Each exceeds $0.16$ and their sum lies in
$[1,1+\log_x2]$. For three coordinates with $t_1>0.41$ take
$(k,l)=(t_3,t_1)$. Then $t_3\le0.295+o(1)$, $s'\ge0.58$,
$3k-l\le 0.475+o(1)$ and $k-l\le-0.115+o(1)$, giving (ii).

For four coordinates split $(1,4)\mid(2,3)$. If the larger side
exceeds $0.5+\delta$ but is at most $0.565$, use (i).
Since $t_2+t_3\le 0.56+o(1)$, only the first side can exceed
$0.565$, in which case $t_4\le0.218$ and $t_1\ge0.347$. Use (ii)
with $(k,l)=(t_4,t_1)$.

For five coordinates split $(1,2)\mid(3,4,5)$. The first side
is at most $0.52+o(1)$, so use (i) if it exceeds $0.5+\delta$.
If the second exceeds $0.5+\delta$, use (iii) with
$k=t_3+t_4$, $l=t_5$, as $s'\le0.6+o(1)$,
$l\le0.2+o(1)$ and $k\le0.44+o(1)$.
For six use $(1,2,3)\mid(4,5,6)$, with the larger side at most
$0.52+o(1)$, and use (i) there if needed, grouping two coordinates
against one. All comparisons involve only monomials as required.

\subsection{Central boxes and endpoints}
Every partition still under consideration has at least two
coordinates on each side,
and both products are between $x^{1/2-\delta}$ and $x^{1/2+\delta}$.
Choose the side of larger product scale, using box endpoints so
that the choice is common to the box. Take one coordinate as $u$,
the rest of this side as $v$, and the other side as $n$.
After dyadic subdivision into a bounded number of pieces we have
\[
 M=UV\gg Y,\quad M\ll Y^{1+2\delta},\quad MN\asymp Y^2,\quad
 \min(U,V)\gg x^{0.16}.
\]
The constants in $\gg,\ll$ absorb endpoint ratios, including
ties. In particular $(0.5+\delta)\cdot0.3<0.16$ gives
$\min(U,V)\ge M^{0.3}$ for large $x$. Since $Q/Y\le Y^{2\theta}$
and $2\delta<\lambda/24$, the length conditions \eqref{lengths}
hold. The $n$ coefficients satisfy \eqref{sw}, so
\eqref{centralbound} proves negligibility for every such box.

\subsubsection*{Maximal estimate}
This gives the dyadic discrepancy estimate for primes. Replacing
the coprime average by $(\pi(y)-\pi(x))/\varphi(q)$ costs at most
$\tau(q)/\varphi(q)$ per modulus. Apply the classical
Bombieri--Vinogradov theorem for the smaller moduli, taking
$B_0$ sufficiently large, and sum dyads. As in
\cite[Section 12]{L}, use a grid of $(\log x)^{A+O(1)}$
endpoints with mesh at most $x(\log x)^{-A-4}$ and increase
the logarithmic saving at each grid point accordingly.
Monotonicity bounds the interpolation error by the increment
of the main term, whose sum over moduli is acceptable. This puts
the maximum over $x<y\le2x$ inside the modulus sum.
For a global upper endpoint $X$, discard the initial range
$y\le X(\log X)^{-A-5}$ by counting all integers in the progressions.
On the remaining dyads $x\gg X(\log X)^{-A-5}$,
$X^{1/2+\eta}\le x^{1/2+\theta}$ for large $X$. This proves the
first estimate in Theorem~\ref{main}. Partial summation and the
prime number theorem give the second one. Higher prime powers cost
$O(X^{1/2+o(1)})$ by the divisor bound on the difference from $a$,
apart from a possible fixed prime power equal to $a$, costing
$O_a(X^{1/2+\eta})$. This completes the proof of
Theorem~\ref{main}.\hfill$\square$

\appendix
\section{The determinant estimate with Pei's bilinear bound}\label{short}
The gain from Proposition~\ref{columnprop} can be isolated
by retaining the convolution bounds and the amplification parameters
in \cite{L}. This already gives \eqref{primebound} with
$\eta=2^{-5000}$ and does not use Sections~\ref{graph}--\ref{central}.

Take exactly the parameters of \cite[Sections 4 and 9--12]{L}
with the following two substitutions. Use $U^3$ wherever the raw
estimate there requires $U^7$, and use $c_3$ in place of $c_7$
in all parameter choices in Section 9 there. Retain the ambient field
size for $s=7$, use $\gamma=1/5$, $b_0=10^{-7}$, and invoke
\cite[Proposition 6.1]{L} only up to $j=3$. Its proof at this
stage invokes \cite[Theorem 1.2 and Appendix C]{P} with three
functions. In Li's notation it gives
\[
 c_2=2\cdot10^{-8}>2^{-26},\qquad
 c_3=\frac{c_2}{2^{11} A_1}.
\]
The replacement in Section 4 is justified directly from
Proposition~\ref{columnprop}. Here $c=c_3/2$ and the original
$\lambda=2^{-27}c$ is used. In Section 4.6 of \cite{L} we may take
$H_1=L^{60}$, $V_1=LM/3$, $W_1=3M$ as above, with the original
$L=Y^\lambda$. All parameter bounds hold, in particular
$60\lambda<10^{-7}$. One function with the given $U^3$ bound
suffices since the second has norm at most one.
Taking $U=Y^{c/2}$ in \eqref{columnbound}, the zero mode is bounded
by $Y^{2-c/2+o(1)} O(H_1^6)$, since $d\le H_1$,
$W_1/V_1\le H_1^2$ and $m\le H_1$. Thus the $L^{40}$
parameter choices in \cite[Section 4.6]{L} are harmless,
as $400\lambda<c/2$ and $40\lambda<10^{-5}$.
The unaltered final conversion gives $\eta=2^{-56} c_3$.

For reproducibility $A_1$ can be bounded entirely by integers.
In \cite[Section 3.2]{L} take $t_1=6$, $P_1=8192$,
$\rho_6=P_1$, $\rho_{k-1}=3\rho_k+3$, $D_0=0$. For $1\le k\le6$
compute
\begin{align*}
 S_k&=k(k+1)/2,\quad n_k=k(S_k+2),\quad
 J_k=S_k(2k-1)^2,\quad G_k=\prod_{l=k}^{n_k-1}\left(2+\binom l{k-1}\right),\\
 L_k&=1+2^{k-1}G_k(6\rho_k+3D_{k-1}+8),\qquad
 D_k=2+kJ_k L_k .
\end{align*}
The bit lengths of $100k(S_k+1)(k+J_k)L_k$ are respectively
$36,67,205,680,1968,4890$ and $D_6$ has bit length $4879$.
Taking the maximum of the former integers and $3D_6+2P_1+5$
gives $A_1<2^{4890}$. Hence $\eta>2^{-4983}>2^{-5000}$.

\section{An entropy bound for gluing cubes}\label{entropy}
A projection argument gives a variant of the cube estimate
in \cite[Lemma 3.2]{P}. In the original order-seven argument of
\cite{L} it gives the increment $2^{-2^{250}}$. This is smaller
than the increment obtained by Pouly in \cite{Shifts}. The point
of the argument is the dependence of the gluing exponent on the
face dimension. It uses no estimates from the main text.

Let $F$ be a partial map on a finite abelian group with values in
an abelian group. For $l\ge k\ge1$ write $p_l$ for the probability
that a random $l$-cube with uniform base $m$ and independent uniform
increments $t_1,\ldots,t_l$ lies in its domain and has vanishing
alternating sum on every $k$-face. Call these cubes admissible.
For $I\subseteq [l]$, $|I|=k-1$, form
\[
 V_I(m)=\sum_{J\subseteq I}(-1)^{|J|}
                         F\left(m+\sum_{j\in J}t_j\right).
\]
Ignore undefined vectors. If $p_l>0$, we obtain the following bound
\begin{equation}\label{glue}
       p_{l+1}\ \ge\ \frac{p_l^2}{4}
                 \left(\frac{p_l}{2l}\right)^{l/(l-k+1)} .
\end{equation}

For each $a\in[l]$ group the coordinates with $a\notin I$ in a
single vector $V^{(a)}$. Fix all increments except $t_a$.
On admissible cubes $V^{(a)}(m)=V^{(a)}(m+t_a)$,
and the two bases are independent uniform before conditioning
on admissibility. If $\pi_a(v)$ denotes the mass of a defined
value at a uniform base, the probability of an admissible cube
with $\pi_a(V^{(a)}(m))<p_l/(2l)$ is at most
$\sum_{\pi_a(v)<p_l/(2l)}\pi_a(v)^2\le p_l/(2l)$.
Deleting all these exceptional events retains probability at
least $p_l/2$ over bases and increments.

Now fix all increments. The set $\mathcal V$ of retained full
vectors has projections of cardinality at most $2l/p_l$ onto
each group avoiding $a$. Every coordinate belongs to exactly
$l-k+1$ projections. Thus Shearer's inequality \cite{Shearer} gives
\[
                |\mathcal V|\le(2l/p_l)^{l/(l-k+1)} .
\]
For a proof take a uniform vector on the nonempty set. Write
each projected entropy by the chain rule in one fixed ordering
of the coordinates. Reducing the conditioning only increases
each conditional entropy, so the sum is at least $l-k+1$ times
the full entropy $\log|\mathcal V|$. The entropy of each
projection is at most the logarithm of its cardinality.

By Cauchy--Schwarz over vectors and then over increments,
the probability that two independent bases with common increments
are retained with identical full vectors is at least the right
side of \eqref{glue}. This gives an admissible $(l+1)$-cube.
Indeed $V_I$ on each old cube is invariant under translation by
any subset of complementary increments, by its face identities.
All new faces therefore have zero alternating sum. The difference
of the bases is an independent uniform new increment.

As $2+l/(l-k+1)\le 3l/(l-k+1)$, we obtain
\[
 p_{n_k}\gg_k p_k^{\widetilde G_k},\qquad
 \widetilde G_k=3^{n_k-k}\binom{n_k-1}{k-1},\qquad
 n_k=k(k(k+1)/2+2).
\]
This application only needs $\widetilde G_k$ to be a valid growth
exponent. In particular it need not be smaller for every small $k$.
Use it in \cite[Lemma 3.4 and Appendix C]{P}. The inequality
$L>\widetilde G_k\eta$ there ensures that the excluded cubes of
proportion $O_k(X^{-L\varepsilon})$ cannot exhaust those furnished
by the growth estimate. The other hypotheses and proof are unchanged.

Write $A'_j$ for the constants of \cite[Section 3.2]{L} with this
choice of growth exponents. With $t_j=\binom{2^{2^j}}2$ the first
bound in \cite[Lemma 3.4]{L}, obtained by iterating the recursion,
gives
\begin{equation}\label{fallback}
 \lgx A'_j\le \lgx(1000t_j^7)+6t_j+
 \sum_{k=1}^{t_j}(7+5\lgx k+k+\lgx\widetilde G_k).
\end{equation}
For $k\le t_5<2^{63}$ we have $n_k\le3k^3$ and $\lgx n_k\le191$.
Using $\lgx 3<8/5$ gives
$\lgx\widetilde G_k\le\tfrac45 k^3+k^2+193k$.
By $\sum_{k\le t}k^3=t^2(t+1)^2/4$, $t_5+1\le2^{63}$ and
$t_j+1\le2^{31}$ for $j\le4$, this yields
\[
 \lgx A'_5\le\tfrac45\,2^{250}+2^{195},\qquad
                    \lgx A'_j\le2^{125}\quad(1\le j\le4).
\]
Indeed the remaining polynomial terms in \eqref{fallback}
are bounded by summing $k^2+194k+322$ and adding the initial
terms. Applying \cite[Appendix A]{L} with the same $c_2$ as there,
\[
 \lgx(1/\eta_{\rm out})<
      157+\sum_{j=1}^5(6-j)\lgx A'_j<2^{250}.
\]
This proves the asserted bound for the order-seven argument.

\section*{AI declaration}
William Zhou supplied the question and the papers of Li and
Pouly~\cite{L,B}. OpenAI Codex (GPT-6) generated the arguments,
text and finite checks and helped with the literature search.
The asymptotic claims have not been independently verified.

\end{document}